\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Arithmetic easiness I: quantum automorphisms and derivations},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Arithmetic easiness\\I: quantum automorphisms and derivations}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Let $A$ be a finite dimensional semisimple algebra over a field $F$ of characteristic $0$. We study its quantum automorphism group $G^+(A)$ near the identity. Distributions detect exactly the symmetries fixing the center pointwise. For $A$ central simple of degree $N\ge2$, order $2d$ is sharp for functions of degree $d$, whereas order $2$ detects all tensor intertwiners. In degree at least $3$ the algebra of second-order jets determines $A$ up to opposite, and retaining the coaction determines the product up to isomorphism.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\textit{2020 Mathematics Subject Classification.} 16T05 (20G42, 17B40, 16K20).\\
\textit{Key words.} Quantum automorphism group, derivation, Hopf algebra, distribution, central simple algebra.
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take $2$ vectors in $\mathbb C^4$. We can multiply them coordinate by coordinate, or arrange their entries in a square and multiply in $M_2(\mathbb C)$. The corresponding quantum automorphism groups $S_4^+$ and $PO_2^+\simeq SO_3$ have the same fusion rules. Even the moments of the main characters of their $4$-dimensional actions agree. How can we tell which product we started with?

One way is to differentiate at the identity. For $S_4^+$ we get no derivations, whereas for $PO_2^+$ we get a Lie algebra of dimension $3$. How much more information does a second derivative carry?

We use the reconstruction of Mrozinski \cite{p:mroz} to recover the product, and the distribution theorem and basis of Bichon \cite{julien:dist} to compute the derivatives.

Let $A$ be a nonzero finite dimensional semisimple algebra over a field $F$ of characteristic $0$. We use the normalized regular trace
$$tr(a)=\frac{Tr(L_a)}{\dim_F A}$$
where $L_a:A\to A$ is left multiplication by $a$. Thus $tr$ is determined by the multiplication and satisfies $tr(1)=1$. We write $G=G^+(A)$ for the quantum automorphism group of $A$ preserving this trace, and $F(G)$ for its coordinate Hopf algebra. The universal coaction
$$\alpha:A\to A\otimes F(G)$$
preserves the product, the unit and $tr$. For $A=F^N$ we get Wang's quantum permutation group $S_N^+$ \cite{wan}, and for $A=M_N(F)$ we get the projective free orthogonal group $PO_N^+$. Mrozinski's reconstruction gives the isomorphism statement.

{\samepage
\begin{introtheorem}
Let $A,B$ be finite dimensional semisimple $F$-algebras of dimension at least $3$. Put $G=G^+(A)$ and $H=G^+(B)$, with universal coactions $\alpha$ and $\beta$, respectively. Every Hopf algebra isomorphism
$$\theta:F(G)\to F(H)$$
comes from a unique algebra isomorphism $f:A\to B$ satisfying $\beta f=(f\otimes\theta)\alpha$.
\end{introtheorem}
\par}

This recovers the classification of the forms of $S_N^+$ in characteristic $0$ in \cite{GL}, including the case $N=6$ raised in \cite{OB}. For $PO_N^+$ we get the central simple algebras of degree $N$. More generally we can start with any direct sum of matrix blocks and follow the multiplication under descent.

Returning to a single algebra $A$, let $I$ be the augmentation ideal of $B=F(G)$, and set $I^\infty=\bigcap_{r\ge1}I^r$. A distribution of order at most $s$ is a linear form vanishing on $I^{s+1}$. Thus $I^\infty$ is precisely the part of $B$ invisible to all these tests. We call $G$ connected if it has no nontrivial finite quantum quotient over $\bar F$. Let $C_d$ be the span of products of at most $d$ coefficients of $\alpha$, including $1$.

{\samepage
\begin{introtheorem}
The ideal $I^\infty$ is generated by the coefficients of $\alpha(z)-z\otimes1$ for $z\in Z(A)$. For every $d\ge1$ one has
$$C_d\cap I^{2d+1}=C_d\cap I^\infty$$
For noncommutative $A$ the order $2d$ is optimal. For $\dim A\ge4$ the group is connected. In every dimension, the distributions separate $B$ precisely when $A$ is central simple. This is strong connectedness.
\end{introtheorem}
\par}

For $S_4^+$ all distributions are multiples of evaluation at the identity. For $PO_2^+$ we can see the difference already in degree $1$. The action on matrices is the sum of the trivial representation and the $3$-dimensional rotation representation. Its coefficients span a space of dimension
$$1+3^2=10$$
The value, the $3$ first derivatives and the $6$ symmetric second derivatives give exactly $10$ coordinates. For the larger matrix blocks the second derivatives need no longer be symmetric.

The same count works in every degree if we take the derivatives in their given order and account for their relations. We call the elements of $B/I^{s+1}$ the jets of order $s$.

{\samepage
\begin{introtheorem}
For $A$ central simple of degree $N\ge2$, the projection $C_d\to B/I^{2d+1}$ is a linear isomorphism for every $d\ge0$. The dimensions $h_j=\dim I^j/I^{j+1}$ satisfy
$$\sum_{j\ge0}h_j t^j=\frac{1}{1-(N^2-1)t+(N^2-1)t^2-t^3}$$
Both assertions hold over any field $F$ for $B=F(PO_N^+)$, with $C_d$ defined by the quadratic coefficients of $O_N^+$.
\end{introtheorem}
\par}

For a matrix block the order $2d$ grows with $d$. Do we also need higher and higher derivatives to recognize the intertwiners between tensor powers?

{\samepage
\begin{introtheorem}
Let $A$ be central simple over $F$, $G=G^+(A)$ and $B=F(G)$. The map
$$q_2:B\to B/I^3$$
is inner faithful, meaning that its kernel contains no nonzero Hopf ideal. For any $k,l\ge0$ a linear map $A^{\otimes k}\to A^{\otimes l}$ is an intertwiner if its intertwining equation holds modulo $I^3$. For $\deg A\ge3$ the order $2$ is optimal.
\end{introtheorem}
\par}

For $N=\deg A\ge2$ the invariant forms have a basis indexed by noncrossing partitions. Each block gives the trace of the product of its entries, in their original order. For example, the flip passes every first derivative test. It fails at order $2$ as soon as the degree is at least $3$. The projective maximality theorem of \cite{threefold} enters here through the split case.

For $N\ge3$ one can even replace $B/I^3$ in the intertwiner test by the $4$-dimensional algebra of upper triangular $3$ by $3$ matrices with equal diagonal entries. This dimension is optimal among quotients of $B/I^3$, even when $A$ is a division algebra. How much does the full algebra of second-order jets remember if we forget which elements came from the coaction?

{\samepage
\begin{introtheorem}
Let $A$ be central simple of degree $N$ over $F$ and $B=F(G^+(A))$. For $N\ge3$ the algebra $B/I^3$ determines $A$ up to passage to the opposite algebra. For $N=2$ it is always $F[x,y,z]/(x,y,z)^3$. In every degree, this algebra together with the linear map
$$(id\otimes q_2)\alpha:A\to A\otimes(B/I^3)$$
on the underlying vector space determines $A$ up to isomorphism.
\end{introtheorem}
\par}

The distinction is arithmetic. Over $\mathbb Q$ there are algebras of degree $3$ which are not isomorphic to their opposites, although all their jet algebras agree. For quaternions we have another choice. If we keep the Lie bracket of first derivatives, we can already distinguish Hamilton's quaternions from $M_2(\mathbb R)$.

For $A$ central simple with an orthogonal involution $\sigma$, we have one more operation on $B$. Over a splitting field we can reverse words in the generators of $O_N^+$, and the restriction to the even part descends to a linear map $r$ on $B$ using $\sigma$.

{\samepage
\begin{introtheorem}
Let $G=G^+(A)$, where $A$ is central simple of degree $N\ge2$ with orthogonal involution $\sigma$. The Lie algebra of first derivatives on $F(G)$ with the map $f\mapsto f\circ r$ determines $(A,\sigma)$ up to isomorphism. Its fixed Lie subalgebra consists of the first derivatives of the corresponding form of $F(O_N^+)$.
\end{introtheorem}
\par}

The paper is organized as follows. Sections 1-3 discuss quantum automorphisms, reconstruction and descent. Sections 4-7 treat connectedness, distributions and the recovery of block sizes. Section 8 identifies the derivations. Sections 9 and 10 study intertwiners and reconstruction at order $2$. Section 11 treats orthogonal involutions and Section 12 gives computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Points and matrices}
\label{first:points}

Let $F$ be a field of characteristic $0$. On $N^2$ coordinates we can put the $2$ products of
$$F^{N^2},\qquad M_N(F)$$
where $N\ge2$. A permutation preserves the first product. Conjugation by an invertible matrix preserves the second. To allow quantum symmetries we write the conditions on the coefficients without assuming that they commute.

{\samepage
\begin{definition}
A right coaction of a Hopf algebra $B$ on a unital associative algebra $A$ is a unital algebra map $\alpha:A\to A\otimes B$ satisfying
$$(\alpha\otimes id)\alpha=(id\otimes\Delta)\alpha,\qquad (id\otimes\varepsilon)\alpha=id$$
It preserves a linear form $\tau$ when $(\tau\otimes id)\alpha(x)=\tau(x)1$ for every $x\in A$.
\end{definition}
\par}

In a basis $e_1,\ldots,e_d$ of $A$ write $\alpha(e_j)=\sum_i e_i\otimes u_{ij}$. Then
$$\Delta u_{ij}=\sum_k u_{ik}\otimes u_{kj},\qquad \varepsilon(u_{ij})=\delta_{ij}$$
and the inverse matrix has entries $S(u_{ij})$. We use the notation $A_L=A\otimes_F L$ for extension to a field $L$.

{\samepage
\begin{definition}
For a nonzero finite dimensional semisimple algebra $A$ the normalized regular trace and its kernel are given by
$$tr(x)=\frac{Tr(L_x)}{\dim_F A},\qquad W_A=\ker tr$$
where $L_x(y)=xy$. We write $G(A)=Aut(A)$ for the classical automorphism group and $G=G^+(A)$ for the quantum automorphism group preserving $tr$. Thus $B=F(G)$ is the universal Hopf algebra coacting on $A$ and preserving $tr$.
\end{definition}
\par}

Every algebra automorphism $f$ preserves $tr$, since $L_{f(x)}=fL_xf^{-1}$. In particular the normalization uses only the product on $A$.

{\samepage
\begin{proposition}
Over a splitting field $L$ we have
$$A_L=\bigoplus_i M_{n_i}(L),\qquad tr(x)=\frac{\sum_i n_i Tr(x_i)}{\sum_i n_i^2}$$
In particular the form $(x,y)\mapsto tr(xy)$ is nondegenerate. The algebra $F(G)$ is generated by the coefficients of $\alpha$ and its construction commutes with scalar extension.
\end{proposition}
\par}

\begin{proof}
Left multiplication on a matrix block acts on each column by the same matrix. This gives the factor $n_i$ and proves nondegeneracy by testing against matrix units. For the coaction let $Q_{ij}=tr(e_i e_j)$. Preservation of the product and trace gives $u^tQu=Q$, whence
$$S(u)=Q^{-1}u^tQ$$
in matrix notation. Thus the inverse coefficients are linear combinations of the original ones. In the universal presentation one imposes preservation of the product, unit and trace, together with the inverse matrix relations. These relations extend to $L$ and give precisely the same presentation there, as in the constructions of Wang \cite{wan} and Bichon \cite{bi3}.
\end{proof}

For instance the units of the $2$ blocks of $F\oplus M_2(F)$ have weights $1/5$ and $4/5$. Over $\mathbb C$ the formula gives $mm^*=(\dim A)id$ for multiplication $m$, by applying $mm^*$ to a matrix unit in each block.

{\samepage
\begin{theorem}
The quantum automorphism groups of the points and of a matrix block are
$$G^+(F^n)=S_n^+,\qquad G^+(M_N(F))=PO_N^+$$
where the second coordinate algebra is the even part of $F(O_N^+)$.
\end{theorem}
\par}

\begin{proof}
For the points, take the primitive idempotents. Multiplicativity gives $u_{ij}u_{ik}=\delta_{jk}u_{ij}$, preservation of the unit gives row sums $1$ and preservation of $tr$ gives column sums $1$. The matrix $Q$ is scalar, so the inverse is $u^t$. Applying the antipode to the row relations gives column orthogonality. These are precisely the magic matrix relations of Wang \cite{wan}.

For the matrix block, let $a$ generate $F(O_N^+)$ with $aa^t=a^ta=1$. The coaction on matrix units is
$$e_{jl}\mapsto\sum_{i,k}e_{ik}\otimes a_{ij}a_{kl}$$
Contraction of the middle indices gives $\delta_{lm}$ in the multiplication of the images of $e_{jl}$ and $e_{mn}$. Contraction of the outer indices gives $\delta_{jl}$ in the trace. The coefficients generate the even subalgebra. The complex identification is the matrix algebra result of \cite{banica}, see also Gromada \cite{p:grom}. Both presentations and the displayed map are defined over $\mathbb Q$. Its kernel and cokernel vanish over $\mathbb C$, hence over $\mathbb Q$ and then over $F$.
\end{proof}

The $2$ coactions both split off the unit. What distinguishes them on the remaining space can already be seen in dimension $4$.

{\samepage
\begin{example}
Suppose $N=2$. In $F^4$ the space of trace $0$ consists of the vectors with coordinate sum $0$. Its projected multiplication is symmetric. In $M_2(F)$ the corresponding space consists of traceless matrices and the projected multiplication is $[x,y]/2$ by the Cayley-Hamilton identity. Thus the symmetry of a single bilinear map distinguishes the $2$ products.
\end{example}
\par}

\section{Reconstruction and isomorphisms}
\label{colin:descent}

The essential construction here is due to Mrozinski. Let us recall his result and explain which part of the proof we need. For a finite dimensional algebra $A$ equipped with a linear functional $\varphi$, the measured algebra condition is the nondegeneracy of $(x,y)\to\varphi(xy)$. The quantum automorphism group $G^+(A,\varphi)$ preserves the unit, multiplication and $\varphi$. In the compact case a faithful state is called homogeneous when the multiplication map $m$ satisfies $mm^*=c\,{id}$ for a scalar $c$, using the scalar product given by the state.

{\samepage
\begin{theorem}[Mrozinski]
Every compact quantum group with the fusion semiring of $SO_3$ is of the form $G^+(A,\varphi)$ for a finite dimensional $C^*$-algebra $A$ of dimension at least $4$ with a homogeneous faithful state $\varphi$.
\end{theorem}
\par}

\begin{proof}
This is the compact reconstruction theorem of Mrozinski \cite{p:mroz}. We recall the multiplication step. Let $W$ be the simple object corresponding to the defining representation of $SO_3$. In $W\otimes W$ the trivial object and $W$ occur once each. Mrozinski constructs and normalizes intertwiners $e:W\otimes W\to\mathbb C$ and $C:W\otimes W\to W$. Absorbing the scalar in front of $e$ into a bilinear form $b$, his product on $\mathbb C\oplus W$ reads
$$(\lambda,x)(\mu,y)= \big(\lambda\mu+b(x,y),\,\lambda y+\mu x+C(x,y)\big)$$
The functional is projection onto the first coordinate. The compatibility relations, positivity and identification of the universal coaction are proved in Mrozinski's compact theorem. For the same product in the algebraic case of type $I_\tau$, see the proof of Proposition 5.4 in~\cite{p:mroz}.
\end{proof}

We use this construction in the other direction. We already have a multiplication and want to recover it after an isomorphism of Hopf algebras. The important point is that once $C$ is normalized, the scalar component $b$ is forced by associativity. This gives a convenient way of using Mrozinski's argument over fields where positivity is unavailable.

{\samepage
\begin{lemma}\label{colin:product}
On $W_A$ put $b_A(x,y)=tr(xy)$ and $C_A(x,y)=xy-b_A(x,y)1$. If $\dim A\ge3$, then $C_A$ is nonzero and determines $b_A$ by the identity
$$C_A(C_A(x,y),z)-C_A(x,C_A(y,z)) =b_A(y,z)x-b_A(x,y)z$$
for $x,y,z\in W_A$.
\end{lemma}
\par}

\begin{proof}
Take the $W_A$ component of $(xy)z=x(yz)$. For $x\ne0$ choose $z$ independent of $x$. The coefficient of $z$ in the basis $x,z$ of their span gives $-b_A(x,y)$. Thus $C_A=0$ would force $b_A=0$, whereas $b_A$ is nondegenerate on the orthogonal complement of the unit.
\end{proof}

This observation removes the apparent freedom of choosing $2$ scalars, one for each of the $2$ intertwiners. Only one scalar remains to be fixed in transferring the product.

The fact that the product $C_A$ is forced only up to scalar has a useful interpretation. Suppose that a comodule $W$ is given and that its space of product intertwiners $W\otimes W\to W$ is one dimensional. Assume one nonzero choice $C$ occurs in a measured algebra $F1\oplus W$ as above. Replacing $C$ by $sC$ for $s\ne0$ multiplies $b$ by $s^2$. The map which is the identity on the scalar line and $s$ times the identity on $W$ carries this rescaled algebra to the original one.

We spell out the isomorphism consequence of Mrozinski's reconstruction \cite{p:mroz}. The point of the formulation is to keep track of the isomorphism itself. Uniqueness is the key to descent.

{\samepage
\begin{theorem}\label{colin:iso}
Let $A,B$ be finite dimensional semisimple algebras over a field $F$ of characteristic $0$, both of dimension at least $3$. Put $G=G^+(A)$ and $H=G^+(B)$, with universal coactions $\alpha$ and $\beta$, respectively. There is a natural bijection
$${\rm Iso}_{F\text{-alg}}(A,B) \ \to\ {\rm Iso}_{F\text{-Hopf}}(F(G),F(H))$$
sending $f$ to the unique $\theta$ satisfying $\beta f=(f\otimes\theta)\alpha$.
\end{theorem}
\par}

\begin{proof}
An algebra isomorphism preserves the normalized regular trace by conjugacy of left multiplications. Transport of the coaction and universality give $\theta$ and its inverse. Composition is preserved.

Work first over an algebraically closed field with both dimensions at least $4$. By the fusion calculation in \cite{banica}, the simple comodules are $W_0=1,W_1=W_A,W_2,\ldots$, with
$$W_j\otimes W_j=W_0\oplus W_1\oplus\ldots\oplus W_{2j}$$
In particular $W_A$ is characterized by having precisely $3$ simple summands in its tensor square. The same calculation applies to $B$. To pass from $\mathbb C$ to any algebraically closed field of characteristic $0$, use the split matrix units over $\overline{\mathbb Q}$. The intertwiner spaces of tensor powers are kernels of linear equations and commute with scalar extension. The decompositions therefore hold over $\overline{\mathbb Q}$ and persist after extension, since split matrix blocks stay split. The tensor powers contain all simples, as the coefficients generate and the fundamental comodule is self-dual.

Given $\theta$, transport the coaction on $W_A$ to $F(H)$. Choose an intertwining isomorphism $L:W_A\to W_B$. The $2$ nonzero maps $LC_A$ and $C_B(L\otimes L)$ are proportional because $W_A$ occurs once in its square. There is a unique rescaling of $L$ for which
$$LC_A(x,y)=C_B(Lx,Ly)$$
Indeed the $2$ sides scale to the first and second powers, respectively. By Schur's lemma the normalized $L$ is independent of the initial choice. Lemma~\ref{colin:product} now gives $b_B(Lx,Ly)=b_A(x,y)$. Extending $L$ by $f(1)=1$ reconstructs an algebra isomorphism, and the coaction identity on the unit and on $W_A$ shows that it induces $\theta$.

In dimension $3$ the split algebra is $F^3$. Its quantum permutation group is the ordinary $S_3$, whose automorphisms are inner and whose center is trivial. This gives the same bijection. A mixed pair with only one dimension equal to $3$ gives no isomorphism, since only one of the Hopf algebras is finite dimensional.

Finally extend a given $\theta$ over $F$ to $\bar F$. Every Galois conjugate of the reconstructed $f$ induces the same $\theta$, and hence equals $f$ by uniqueness. Its entries belong to $F$, as desired.
\end{proof}

The cutoff at $3$ is necessary. For $F^2$ the nontrivial exchange acts by trivial conjugation on $S_2$. In fact all quadratic \'etale algebras give the same Hopf algebra.

Applied to $A=B$, the bijection is an isomorphism of groups. It concerns a Hopf algebra with no prescribed matrix of generators. The distinguished comodule is identified by its tensor square, so the resulting statement is stronger than classifying changes of basis of a specified action.

\section{Descent and projective forms}
\label{p:proj}

A form of an algebra over $F$ is an algebra becoming isomorphic to it over an algebraic closure $\bar F$. For Hopf algebras we require the isomorphism to preserve all the structure maps. In characteristic $0$ we may use the Galois group $\Gamma$ of $\bar F/F$ throughout. Given a trivialization of the form over $\bar F$, comparing this trivialization with its conjugates gives a family of automorphisms $c_\gamma$ with
$$c_{\gamma\eta}=c_\gamma\,\gamma(c_\eta)$$
A change of trivialization by $b$ replaces $c_\gamma$ by $bc_\gamma\gamma(b)^{-1}$. In the present setting the data descend to finite extensions, since the isomorphisms and their inverses are specified on finitely many generators.

{\samepage
\begin{corollary}\label{colin:forms}
Let $A$ be a semisimple $F$-algebra of dimension at least $3$ in characteristic $0$, and put $G=G^+(A)$. The Hopf forms of $F(G)$ correspond to the forms of $A$. In particular, over the splitting field the automorphism groups for $F^n$ and $M_N(F)$ are $S_n$ and $PGL_N$, respectively, for $n\ge3$ and $N\ge2$.
\end{corollary}
\par}

\begin{proof}
Theorem~\ref{colin:iso} identifies the $2$ automorphism groups over $\bar F$ compatibly with Galois conjugation. Thus the cocycles and changes of trivialization agree. For the examples use the primitive idempotents of $F^n$ and the Skolem-Noether theorem for $M_N(F)$.
\end{proof}

For the points, this recovers the characteristic $0$ classification of \cite{GL} and explains directly why there is no exception at $n=6$. Reconstructing the product of functions on the $6$ points also recovers the $6$ primitive idempotents. For a matrix algebra the corresponding changes of coordinates are inner by Skolem-Noether. Over a ring the same proof can fail. The unit need not split off as a comodule, and a simple complement can become reducible on reduction.

For a split semisimple algebra there is also a description allowing several blocks of one size. In it the center can have a nontrivial Galois action.

{\samepage
\begin{proposition}
Fix integers $m_n\ge0$ of finite support with $\sum_n m_n n^2\ge3$. Put $A=\prod_n M_n(F)^{m_n}$ and $G=G^+(A)$. The Hopf forms of $F(G)$ are classified by the following data up to isomorphism. For each $n$ with $m_n>0$ take a finite \'etale algebra $Z_n$ of rank $m_n$ over $F$, and a central simple algebra of degree $n$ over each field factor of $Z_n$. The isomorphisms allow isomorphisms of the centers.
\end{proposition}
\par}

\begin{proof}
By Corollary~\ref{colin:forms} it suffices to classify the forms of $A$. Each simple summand of a semisimple algebra has a field as center. Upon splitting, it yields one matrix block for each embedding of that field into $\bar F$, and all these blocks have the same size. Group together the centers for a given size. Conversely the direct product of the specified algebras, viewed as an $F$-algebra, gives the required form. The primitive central idempotents identify the simple summands intrinsically.
\end{proof}

For instance, take $m_2=2$ and all other $m_n=0$. One possibility is a pair of quaternion algebras over $F$. Another is a single quaternion algebra over a quadratic field extension of $F$, regarded as an $8$-dimensional algebra over $F$. In the first case the $2$ central idempotents already belong to the algebra over $F$. In the second the Galois group exchanges them after splitting.

For a single matrix block we can make the descent explicit. The changes of coordinates must include all automorphisms of the matrix algebra, including those which do not preserve transpose.

Let $F$ be a field of characteristic $0$ and $N\ge2$. The coordinate Hopf algebra $F(O_N^+)$ is generated by the entries of $u=(u_{ij})$ with $uu^t=u^tu=I$. Its even part is
$$E_N=F(PO_N^+) =\langle u_{ij}u_{kl}\mid 1\le i,j,k,l\le N\rangle\subset F(O_N^+)$$
for the unital subalgebra generated by products of length $2$. This is a Hopf subalgebra by the formulas for the coproduct and antipode. It is also the algebra generated by the coefficients of the coaction
$$\alpha:M_N(F)\to M_N(F)\otimes E_N,\qquad \alpha(x)=u(x\otimes1)u^t$$
Indeed, the $(i,k)$ entry of $\alpha(e_{jl})$ is $u_{ij}u_{kl}$. The orthogonality relations give multiplicativity and preservation of the trace. This is the matrix algebra description of the projective free orthogonal quantum group, see \cite{banica} and Gromada \cite{p:grom}. We give the action on coefficients explicitly, since the ground field need not be algebraically closed. Its exhaustiveness follows from Mrozinski's reconstruction \cite{p:mroz}.

{\samepage
\begin{lemma}\label{p:alpha}
For $P\in GL_N(F)$ put $T=P^{-1}uP$ and $S=P^tuP^{-t}$, where $P^{-t}=(P^{-1})^t$. The formula
$$\theta_P(u_{ij}u_{kl})=T_{ij}S_{kl}$$
defines a faithful action of $PGL_N(F)$ by Hopf automorphisms of $E_N$. If $P^tP$ is scalar, the action is the restriction of the change of generators $u\to P^{-1}uP$ in $F(O_N^+)$.
\end{lemma}
\par}

\begin{proof}
We alternate the representation and its dual. The scalar entries of $P$ commute with the coefficients of $u$. Thus $T^t=P^t u^t P^{-t}$ and $S^t=P^{-1}u^tP$. Using $uu^t=u^tu=I$ we get
$$TS^t=ST^t=T^tS=S^tT=I$$
Consequently the $N$ by $N$ matrix with entries
$$
w_{ij}=\begin{pmatrix}0&T_{ij}\\S_{ij}&0\end{pmatrix}
$$
satisfies both orthogonality relations over $M_2(F(O_N^+))$. The resulting algebra map $F(O_N^+)\to M_2(F(O_N^+))$ sends every even word to a diagonal matrix. Its upper left entry therefore defines an algebra map on $E_N$, with the stated formula. Both $T$ and $S$ are corepresentations, so this map preserves coproduct and counit. Direct substitution gives $\theta_P\theta_Q=\theta_{PQ}$ and $\theta_I={id}$. If $P^tP$ is scalar, we have $S=T$.

Write $L_P(x)=PxP^{-1}$. On matrices the formula reads
$$({id}\otimes\theta_P)\alpha=(L_P^{-1}\otimes{id})\alpha L_P$$
Thus any element of the kernel gives an intertwiner $L_P$. On the traceless matrices the coaction is absolutely irreducible, by the decomposition $u^{\otimes2}=1\oplus v$ for $O_N^+$, see \cite{bic,GL}. Hence $L_P$ is scalar there. Since it preserves commutators and some commutator is nonzero, that scalar is $1$. Thus $P$ is scalar, as claimed.
\end{proof}

For the converse we use Theorem~\ref{colin:iso}. In this example the product on the traceless matrices and its scalar part are
$$C(x,y)=xy-\frac{{Tr}(xy)}{N}I,\qquad b(x,y)=\frac{{Tr}(xy)}{N}$$
The associator in Lemma~\ref{colin:product} shows why preserving the first, after rescaling, forces preservation of the second.

{\samepage
\begin{theorem}\label{p:aut}
Over an algebraically closed field of characteristic $0$ we have
$${Aut}_{\rm Hopf}(E_N)=PGL_N$$
via the action of Lemma~\ref{p:alpha}. This identification commutes with the action of field automorphisms.
\end{theorem}
\par}

\begin{proof}
For $G=G^+(M_N(F))=PO_N^+$ we have $E_N=F(G)$. Here the simple comodule on the traceless matrices is the constituent $r_2$ of the orthogonal fusion sequence. Indeed $u^{\otimes2}=1\oplus r_2$, and the simple comodules of $E_N$ are the even members, since the even tensor powers span its coefficients. In particular $r_2\otimes r_2=1\oplus r_2\oplus r_4$.

By Theorem~\ref{colin:iso} each Hopf automorphism is induced by a unique algebra automorphism of $M_N$. By Skolem-Noether this is $L_P$ for a unique projective class of $P$. The coaction identity in Lemma~\ref{p:alpha} gives exactly $\theta_P$. The formulas are defined over $\mathbb Q$, which proves the equivariance assertion.
\end{proof}

The argument includes $N=2$. In this case $C(x,y)=[x,y]/2$ on the traceless matrices, so one recognizes the familiar $3$-dimensional Lie algebra.

\section{Connectedness over a field}

For a classical algebraic group in characteristic $0$, differentiation at the identity sees the identity component. This suggests comparing $2$ questions about $G$. Does $G$ have a nontrivial finite quotient? Do the derivatives at the identity separate the functions on $G$? Even the examples of points and matrices give different answers to the second question.

We use Wang's connectedness \cite{wang:simple}, studied by Cirio, D'Andrea, Pinzari and Rossi \cite{cdpr} in their construction of the identity component $G^0$. We formulate the condition geometrically, so it can be checked after splitting. Throughout this section $F$ has characteristic $0$ and $B=F(G)$ is a Hopf algebra.

{\samepage
\begin{definition}
We call $G$ connected if the only finite dimensional Hopf subalgebra of $B_{\bar F}$ is $\bar F1$. In other words, after passage to the algebraic closure, $G$ has no nontrivial finite quantum quotient.
\end{definition}
\par}

The direction of the maps matters. A quotient of $G$ gives a subalgebra of functions by pullback. A quantum subgroup of $G$ gives a quotient of the function algebra by restriction.

{\samepage
\begin{proposition}\label{ordinary:connected}
For $G=G^+(A)$, with $A$ nonzero finite dimensional and semisimple over $F$, we have
$$G\text{ is connected}\quad\Longleftrightarrow\quad \dim_F A=1\ \text{ or }\ \dim_F A\ge4$$
For $\dim_F A\ge4$ every nontrivial Hopf subalgebra over $\bar F$ is the whole coordinate algebra.
\end{proposition}
\par}

\begin{proof}
Over $\bar F$ the first $3$ cases give the ordinary groups $S_1,S_2,S_3$. For $\dim_F A\ge4$ we use the argument of Wang \cite{wang:simple} with the fusion rules of \cite{banica}. A Hopf subalgebra is a sum of simple coefficient coalgebras, since the ambient coalgebra is cosemisimple. If a summand other than the scalars occurs, say the one belonging to $W_j$ with $j\ge1$, the subalgebra contains all the coefficients of
$$W_j\otimes W_j=W_0\oplus W_1\oplus\ldots\oplus W_{2j}$$
In particular it contains the coefficients of $W_1=W_A$ and hence all the generators. These tensor products also show that arbitrarily large indices occur. The algebra is therefore infinite dimensional.
\end{proof}

For the second question we can work directly over $F$. Put $I=\ker\varepsilon$ and $I^0=B$. A product of $r+1$ functions vanishing at the identity has all its derivatives through order $r$ equal to zero. This motivates the following definition without coordinates.

{\samepage
\begin{definition}
A distribution of order at most $r$ is a linear form on $B$ vanishing on $I^{r+1}$. We put
$$R_r=B/I^{r+1},\qquad {\rm Dist}(B)=\bigcup_{r\ge0}R_r^*,\qquad I^\infty=\bigcap_{r\ge1}I^r$$
Following Bichon \cite{julien:dist}, we call $B$ distribution separated when $I^\infty=0$. We then say that $G$ is strongly connected.
\end{definition}
\par}

Over $\mathbb C$ this is the strong connectedness introduced by Franz, Freslon and Skalski \cite{julien:ffs} for compact quantum groups. Their definition uses the polynomial Hopf algebra. Over $F$ as well, the common kernel of the distributions is exactly $I^\infty$. The word distribution here refers to linear forms on the jets $R_r$. Distributions on compact subsets of $p$-adic fields involve a different notion of order.

{\samepage
\begin{proposition}\label{strong:connected}
The ideal $I^\infty$ is a Hopf ideal and commutes with arbitrary extension of the ground field. The quotient
$$F(G^{00})=B/I^\infty$$
defines the largest strongly connected quantum subgroup of $G$. Strong connectedness implies connectedness.
\end{proposition}
\par}

\begin{proof}
The counit vanishes on the intersection and the antipode preserves it. Since $\Delta I\subset I\otimes B+B\otimes I$, for $p,q\ge1$ we have
$$\Delta I^{p+q-1}\subset I^p\otimes B+B\otimes I^q$$
The quotient maps $B/I^\infty\to B/I^r$ separate every finite dimensional subspace already for one sufficiently large $r$, by the descending chain condition on that subspace. Apply this to both legs of a finite tensor. The displayed inclusions show that $\Delta I^\infty$ vanishes after passing to $B/I^\infty$ in both legs. This proves the Hopf ideal assertion.

For an extension $L/F$ the augmentation powers become $I^r\otimes_F L$. Expanding in a basis of $L$ over $F$ shows that their intersection becomes $I^\infty\otimes_F L$. The powers in $B/I^\infty$ are $I^r/I^\infty$, with zero intersection. Any restriction to a distribution separated quotient kills $I^\infty$, proving maximality.

Suppose now that $I^\infty=0$. Over $\bar F$ take a finite dimensional Hopf subalgebra $D$ with augmentation ideal $K$. Since $K^r\subset (I^r)_{\bar F}$, the ideal $K$ is nilpotent. If $K\ne0$, then $K/K^2\ne0$, so $D^*$ has a nonzero primitive element $x$. Its powers are linearly independent in characteristic $0$. Indeed in a shortest monic relation of degree $m\ge2$ the coproduct has coefficient $m$ at $x^{m-1}\otimes x$, impossible in the basis of powers below $m$. A scalar primitive is zero. This contradicts finite dimensionality and proves connectedness.
\end{proof}

This argument also explains a difference between the finite jets and the full intersection. A single $R_r$ is an algebra, but the coproduct need not pass to it. For instance on the additive group $\Delta(x)=x\otimes1+1\otimes x$ and $\Delta(x^2)$ has the surviving term $2x\otimes x$ modulo $x^2$ in each leg.

{\samepage
\begin{example}
For $B=F(S_n^+)$ the off-diagonal entries of the magic matrix are idempotents in $I$. They generate $I$ by the row sum relations, so
$$I=I^2=I^\infty,\qquad G^{00}=\{1\}$$
For $n\ge4$ the group is nevertheless connected by Proposition~\ref{ordinary:connected}.
\end{example}
\par}

Franz, Freslon and Skalski \cite{julien:ffs} observed the contrast over $\mathbb C$ between $S_{N^2}^+$ and $PO_N^+$. Their fusion rules agree, while all functions on the latter can be distinguished at the identity. The comparison makes sense over a field without any choice of a norm.

\section{Distributions and the center}

Bichon's distribution theorem \cite{julien:dist} works over an arbitrary field. We recall the $2$ presentations needed for the computation. Over any field the Hopf algebra $U=F(GL_N^+)$ is generated by $2$ matrices $u,v$ of coefficients subject to
$$uv^t=v^tu=vu^t=u^tv=1$$
The Hopf algebra $B(Q)$ attached to an invertible matrix $Q$ is generated by the entries of a matrix $a$ with $a^tQa=Q$ and $aQ^{-1}a^t=Q^{-1}$, see \cite{bic,dla}. In both cases the matrices are corepresentations, with antipode given by inversion.

{\samepage
\begin{theorem}[Bichon]\label{julien:theorem}
Over any field, the universal cosovereign algebra of Kac type $U=F(GL_N^+)$ is distribution separated for $N\ge2$. For the bilinear form algebra $B(Q)$, with $Q$ invertible and symmetric or antisymmetric, put
$$J=\ker\left(B(Q)\to F[\mathbb Z_2],\quad a_{ij}\mapsto\delta_{ij}g\right)$$
where $a$ is the generating matrix and $g$ generates $\mathbb Z_2$. Then $\bigcap_{r\ge1}J^r=0$. In characteristic $2$, $B(Q)$ itself is distribution separated.
\end{theorem}
\par}

\begin{proof}
For $N=1$ the map defining $J$ is an isomorphism. For $N\ge2$ these are Theorems 1.1, 3.1 and 3.4 of Bichon \cite{julien:dist}. Write $I_U$ for the augmentation ideal of $U$. In terms of the generating matrices $u,v$ put
$$x_{ij}=u_{ij}-\delta_{ij},\qquad z_{ij}=u_{ij}+v_{ji}-2\delta_{ij}$$
By Proposition 2.3 of \cite{julien:dist} the reduced words form a basis of $U$. They are the words in $x,z$ avoiding the adjacent pairs
$$x_{i1}x_{1j},\qquad x_{i1}z_{1j},\qquad x_{Nj}x_{iN},\qquad x_{Nj}z_{iN}$$
Give $x$ weight $1$ and $z$ weight $2$. Each reduction replaces a pair by terms of length at most $2$, and the weight never decreases by Lemma 2.4 of \cite{julien:dist}. By Proposition 2.5 there, the reduced words of weight at least $r$ form a basis of $I_U^r$. This proves separation for $U$.

For $B(Q)$, Bichon gives an embedding into $U\rtimes F[\mathbb Z_2]$ sending $J^r$ into $I_U^r\otimes F[\mathbb Z_2]$. Thus the powers of $J$ have zero intersection. In characteristic $2$ the augmentation ideal of $F[\mathbb Z_2]$ has square zero, whence $I^{2r}\subset J^r$ for the augmentation ideal $I$ of $B(Q)$.
\end{proof}

It is important here to keep the $2$ ideals apart. Outside characteristic $2$ the quotient by $J$ retains both signs. The projective algebra, on the other hand, has only even words, on which the signs agree.

{\samepage
\begin{proposition}\label{julien:parity}
Over any field take $R=B(I_N)=F(O_N^+)$, let $E=F(PO_N^+)$ be its even part, and put $K=\ker\varepsilon_E$. Then
$$K^r=E\cap J^r$$
for every $r\ge1$. In particular $E$ is distribution separated.
\end{proposition}
\par}

\begin{proof}
On $E$ the quotient map in Theorem~\ref{julien:theorem} is the counit times $1$, so $E\cap J=K$. Even in characteristic $2$ the elements $1,g$ are linearly independent. Thus $J$ is graded by parity. For an odd $b\in J$ we have
$$b=\sum_i(ba_{i1})a_{i1}=\sum_i a_{i1}(a_{i1}b)$$
with all even products in $K$. Hence $J=KR=RK$, giving $J^r=K^r R$. Its even part is $K^r E=K^r$.
\end{proof}

There is also a simple reason for the Kac assumption in the compact case, see Franz, Freslon and Skalski \cite{julien:ffs} and the general discussion in \cite{julien:nogo}. Indeed for $x\in I$ the antipode identity gives $S(x)=-x$ modulo $I^2$. Thus $S^2$ acts trivially on every $I^r/I^{r+1}$. Any eigenvector of $S^2$ with eigenvalue different from $1$ belongs to $I^\infty$, by induction starting with the counit. When $S^2$ is diagonalizable, distribution separation therefore implies $S^2={id}$. The diagonalizability hypothesis in this last argument matters over general fields.

Suppose now that $A$ is a sum of matrix algebras. Which functions on $G^+(A)$ are killed by all distributions at the identity? A first idea would be to work out how the quantum group permutes the blocks. We can answer the question directly by looking at the center.

{\samepage
\begin{theorem}\label{julien:blocks}
For a nonzero finite dimensional semisimple algebra $A$ over a characteristic $0$ field $F$, let $G=G^+(A)$, $B=F(G)$ and put $I=\ker\varepsilon$. Then $I^\infty$ is the ideal generated by the coefficients of
$$\alpha(z)-z\otimes1,\qquad z\in Z(A)$$
In particular the strongly connected component $G^{00}$ is the one fixing the center pointwise. Over a splitting field $L$, with $A_L=\bigoplus_i M_{n_i}(L)$, we have
$$(B/I^\infty)_L=L(PO_{n_1}^+) *\ldots * L(PO_{n_s}^+)$$
where $*$ denotes the free product over $L$ and a block of size $1$ contributes $L$. Distribution separation holds precisely when $A$ is central simple.
\end{theorem}
\par}

\begin{proof}
Denote the indicated ideal by $D$. It is a Hopf ideal. Indeed in a basis starting with a basis of the center the relations set the corresponding columns of the coaction matrix equal to those of the identity. This property is preserved under products and inversion, giving the coproduct and antipode conditions, and the counit condition is immediate.

We can work over a finite splitting field. Extension of scalars preserves the center, the universal presentation and all the powers of $I$. It also commutes with their intersection, as is seen by expanding in a field basis.

Write $e_i$ for the units of the matrix blocks. In block $j$ the image of $e_i$ is an idempotent matrix $P_{ji}$ with counit $\delta_{ij}1_{n_j}$. For $i\ne j$ its entries belong to $I$, and hence to every $I^r$, since
$$P_{ji}=P_{ji}^r$$
Summing over $i$ gives $1_{n_j}$ and takes care of the diagonal block as well. This proves $D\subset I^\infty$.

On killing $D$ the coaction preserves each block. Conversely the block coactions can be chosen independently since the regular trace before normalization restricts to $n_i{Tr}$ on block $i$. The universal property therefore identifies $B/D$ with the displayed free product, using the matrix algebra identification in Section~\ref{first:points}.

Each factor is distribution separated by Proposition~\ref{julien:parity}. To see that the free product has the same property, denote its augmentation ideal by $K$ and those of the factors by $K_i$. As a vector space $K$ is the direct sum of the spaces
$$K_{i_1}\otimes\ldots\otimes K_{i_l},\qquad l\ge1,\quad i_j\ne i_{j+1}$$
In such a summand the part of $K^r$ is the sum of
$$K_{i_1}^{r_1}\otimes\ldots\otimes K_{i_l}^{r_l}, \qquad r_j\ge1,\quad r_1+\ldots+r_l\ge r$$
Indeed, the order of a product in a single factor is at least the sum of the orders, and conversely these tensors are products of at least $r$ elements of $K$.

Given a nonzero component of length $l$, truncating each factor modulo a sufficiently high power $m$ preserves a nonzero tensor. This follows by separation on the finite dimensional subspaces containing its entries. Such a truncation kills the component of $K^r$ when $r>l(m-1)$. Hence $K^\infty=0$, proving $I^\infty=D$.

Finally the fixed space for the original coaction over the splitting field consists of scalars, by the decomposition $1\oplus W_A$ in dimension at least $4$ and by ordinary permutations in smaller dimensions. Thus $D=0$ exactly when $Z(A)=F$.
\end{proof}

For example, a quartic field and a quaternion division algebra over $\mathbb Q$ are both simple of dimension $4$. In the first case distributions see only the identity. In the second they separate all functions. In dimension $5$, for $A=F\oplus M_2(F)$, what remains is precisely the quantum symmetry of the matrix block, namely $PO_2^+$.

Combined with Corollary~\ref{colin:forms}, the theorem applies to all forms of the projective free orthogonal quantum group. This includes central simple algebras having no orthogonal involution over the ground field. No lift of a projective form to an orthogonal form was used.

\section{Reduced words and jets}
\label{julien:order}

Distribution separation allows arbitrarily high orders. For the matrix block there is an exact answer in each degree. This time the $2$ measurements on Bichon's words, length and weight, must be used together.

{\samepage
\begin{theorem}\label{julien:sharp}
Let $E=F(PO_N^+)$, over any field, with $N\ge2$, and write $K=\ker\varepsilon_E$. Let $C_d$ be the span of the products of at most $d$ coefficients $a_{ij}a_{kl}$, including $1$. Then
$$C_d\cap K^{2d+1}=0,\qquad C_d\cap K^{2d}\ne0$$
for every $d\ge1$. The same holds for the coefficients of the coaction on any central simple algebra of degree $N$ in characteristic $0$.
\end{theorem}
\par}

\begin{proof}
In Bichon's embedding for $Q=I_N$ we have $a_{ij}\to u_{ij}g$ with $g$ exchanging $u$ and $v$. An even word therefore maps to a product of alternating entries of $u$ and $v$. In the notation of Theorem~\ref{julien:theorem} we have
$$u_{ij}=\delta_{ij}+x_{ij},\qquad v_{ij}=\delta_{ij}-x_{ji}+z_{ji}$$
In a word in the $a_{ij}$ transpose the indices in the even positions when reading its index sequence. Exclude adjacent index pairs of the types
$$(i,1)(1,j),\qquad (N,j)(i,N)$$
The remaining words span $B(I_N)$. In fact, according to the position of the first letter of the pair, we must eliminate the following products in the original coordinates.
$$
\begin{array}{|c|cc|}\hline
& (i,1)(1,j)&(N,j)(i,N)\\ \hline
{\rm odd}&a_{i1}a_{j1}&a_{Nj}a_{Ni}\\
{\rm even}&a_{1i}a_{1j}&a_{jN}a_{iN}\\ \hline
\end{array}
$$
In each case orthogonality replaces the product by a scalar minus the sum over the other contracted indices. At fixed length the transposed sequence decreases lexicographically when we order the rows increasingly and the columns decreasingly. Scalar terms shorten the word by $2$, leaving the parity of all subsequent positions unchanged.

Write a nonzero element as a sum of distinct remaining words with nonzero coefficients and let $l$ be their greatest length. Each word of length $l$ contributes, up to sign and the final $g^l$, a distinct reduced word of length $l$ consisting entirely of $x$'s. Indeed all choices of $x,z$ at full length are reduced by the $2$ exclusions. Terms using a scalar are shorter and Bichon's reductions can never bring them back to length $l$. Thus a term of weight $l$ survives in the image. Since $J^{l+1}$ maps into $I_U^{l+1}\otimes F[\mathbb Z_2]$, the element cannot belong to $J^{l+1}$.

For $C_d$ we have $l\le2d$, proving the first assertion by Proposition~\ref{julien:parity}. For sharpness one entry suffices. We have
$$a_{12}^2=\sum_i(a_{12}a_{i1})(a_{i1}a_{12})\in K^2$$
by column orthogonality, and $a_{12}^{2d}$ takes value $1$ at the transposition $(12)$. Finally both intersection statements descend because coefficient spaces, augmentation powers and intersections commute with scalar extension.
\end{proof}

The proof also gives a word basis. As a check on the convention for alternating indices, the program \texttt{projective.py} compares the word count with $\sum_{j=0}^d b_{2j}^2$ in characteristic $0$, where $b_0=1$, $b_1=N$ and $b_{j+1}=Nb_j-b_{j-1}$ are the simple dimensions for $O_N^+$. The first values of $\dim C_d$ are
$$
\begin{array}{|c|rrr|}\hline
N\backslash d&1&2&3\\ \hline
2&10&35&84\\
3&65&3090&145219\\
4&226&43907&8517828\\ \hline
\end{array}
$$
For instance the space of degree at most $2$ at $N=4$ has dimension $43907$. Distributions of order $4$ suffice and those of order $3$ do not. In fact there are exactly $43907$ independent distributions of order at most $4$, as we now show.

Fix $N\ge2$ over an arbitrary field $F$, and put $R=B(I_N)$, $E=R_{\rm even}$ and $K=\ker\varepsilon_E$. Keep the sign ideal $J$ from Theorem~\ref{julien:theorem}. The $2$ measurements of a word in the proof of Theorem~\ref{julien:sharp} give a little more information if we work with both parities.

{\samepage
\begin{theorem}\label{jets:exact}
Let $V_l\subset R$ be the span of words of length at most $l$ and parity $l$ in the orthogonal coefficients, with $l\ge0$. Projection induces linear isomorphisms
$$V_l\to (R/J^{l+1})_{l\bmod 2},\qquad C_d\to E/K^{2d+1}\quad(l=2d)$$
Here the first target denotes one parity component. With $h_j=\dim K^j/K^{j+1}$, where $K^0=E$, we have
$$\sum_{j\ge0} h_j t^j=\frac{1}{1-(N^2-1)t+(N^2-1)t^2-t^3}$$
The assertion for $C_d$ and the formula for $h_j$ also hold for $F(G)$ when $G=G^+(A)$ and $A$ is a central simple $F$-algebra of degree $N$ in characteristic $0$.
\end{theorem}
\par}

\begin{proof}
The maximal length argument in Theorem~\ref{julien:sharp} proves injectivity for either parity. For surjectivity set
$$b=a_{11},\qquad X_{ij}=a_{ij}-\delta_{ij}b$$
The $X_{ij}$ generate $J$ as a $2$-sided ideal. Indeed after setting them equal to zero the only generator left is $b$ with $b^2=1$, and the quotient maps onto $F[\mathbb Z_2]$. Row orthogonality first gives $b^2-1=-\sum_{j>1}X_{1j}^2\in J^2$. Applying it to $2$ arbitrary rows gives
$$\delta_{ij} b^2 + bX_{ji}+X_{ij}b+\sum_k X_{ik}X_{jk}=\delta_{ij}$$
Consequently $bX_{ji}=-X_{ij}b$ modulo $J^2$.

In $J^s/J^{s+1}$, write each product with $s$ marked factors $X_{ij}$, reducing the intervening coefficients modulo $J$ to linear combinations of $1,b$. Move all copies of $b$ to the right by the last congruence. An error term then belongs to $J^{s+1}$, since the other $s-1$ marked factors are still present. Cancel pairs of $b$'s using $b^2=1$ modulo $J$. We obtain products of $s$ letters $X_{ij}$ followed by at most one copy of $b$. For $s=0$ the same assertion follows from the sign quotient.

For $s\le l$ in parity $l$ the required length is $s$ when the parities agree, and $s+1$ otherwise. Both lengths are at most $l$. Thus $V_l\cap J^s$ maps onto the required component of $J^s/J^{s+1}$. Successive subtraction for $s=0,\ldots,l$ proves surjectivity. In even degree use $V_{2d}=C_d$ and Proposition~\ref{julien:parity}.

Right multiplication by $b$ interchanges the parity components of each layer and squares to the identity there. Hence both components have dimension $h_s$. For the reduced words of length exactly $l$, the original row indices exclude the adjacent pair $(N,N)$ at odd starting positions and $(1,1)$ at even ones. For the columns the $2$ exclusions are interchanged. The row and column choices are independent. If the count for a single list is $b_l$, appending a letter gives $N b_{l-1}$ choices and one must subtract $b_{l-2}$ forbidden endings. Every allowed prefix of length $l-2$ permits the first letter of that forbidden pair, since successive forbidden letters differ. Thus $b_0=1$, $b_1=N$ and $b_l=Nb_{l-1}-b_{l-2}$. The $2$ dimension counts give
$$\sum_{s=0}^l h_s=\dim V_l=\sum_{0\le j\le l/2} b_{l-2j}^2$$
Subtracting the equality at $l-2$ yields $h_l+h_{l-1}=b_l^2$ with negative subscripts interpreted as zero. The recurrence for $b_l$ gives
$$b_l^2-(N^2-1)b_{l-1}^2+(N^2-1)b_{l-2}^2-b_{l-3}^2=0\qquad(l\ge3)$$
Multiplying the series of the squares by the corresponding cubic gives $1+t$, proving the formula. Finally all the finite quotients and coefficient spaces commute with extension to a splitting field. This proves the last assertion.
\end{proof}

At $N=2$ this gives $h_s=\binom{s+2}{2}$. At $N=4$ the first $5$ dimensions are $1,15,210,2926,40755$. Their sum gives the dimension of $C_2$ computed by counting words.

We can now combine the matrix calculation with the center calculation. For a general algebra, the right question is how quickly the common kernel of all distributions is reached in each degree.

{\samepage
\begin{theorem}\label{julien:finite}
Let $A$ be a nonzero finite dimensional semisimple algebra over a field $F$ of characteristic $0$. Put $G=G^+(A)$. Let $I$ be the augmentation ideal of $F(G)$ and $C_d$ the span of products of at most $d$ coaction coefficients, including $1$. For $d\ge1$ we have
$$C_d\cap I^{2d+1}=C_d\cap I^\infty$$
If $A$ is noncommutative, the inclusion $C_d\cap I^\infty\subset C_d\cap I^{2d}$ is strict.
\end{theorem}
\par}

\begin{proof}
Pass to a splitting field and to the quotient by $I^\infty$ in Theorem~\ref{julien:blocks}. The image of $C_d$ is precisely the space of degree at most $d$ in the block coefficients together. The image of $I^r$ is $K^r$ for the augmentation ideal $K$ of this free product.

In each factor choose a basis of its augmentation ideal adapted to increasing coefficient degree. That is, extend a basis in degree at most $e-1$ to one in degree at most $e$, assigning degree $e$ to the additional vectors. The alternating basis tensors of total degree at most $d$, together with $1$, span the image of $C_d$. To see this, subtract the counit of each letter and multiply any adjacent entries belonging to the same factor.

Take a nonzero component in one alternating summand. In its expansion select a basis tensor with nonzero coefficient whose degrees $(e_1,\ldots,e_l)$ have maximal sum. On each factor take the coordinate functional picking its specified basis vector among those of degree at most $e_j$. By Theorem~\ref{julien:sharp} this functional extends to the whole factor ideal vanishing on $K_{i_j}^{2e_j+1}$, since the finite space injects into the corresponding quotient.

The tensor product of these functionals picks exactly the selected coefficient. Indeed any other degree list with at most the same sum has a smaller entry somewhere, unless the lists coincide. Extend by zero on the other summands. The formula for $K^r$ in Theorem~\ref{julien:blocks} shows that this functional kills $K^{2d+1}$, since $2\sum_j e_j\le2d$. The counit handles the scalar component.

Finally a matrix block of size at least $2$ supplies the element $a_{12}^{2d}$ in the quotient. Lift it in degree at most $d$. It belongs to $I^{2d}$ since its image belongs to $K^{2d}$ and the kernel $I^\infty$ is contained in $I^{2d}$. It survives modulo $I^\infty$. Strict inclusion descends by scalar extension.
\end{proof}

This gives $2$ rather different answers to the question of recovering a finite algebra. The whole Hopf algebra determines the multiplication up to isomorphism by Mrozinski's construction in dimension at least $3$. Distributions see only the symmetries fixing the center, and on this quotient the order needed grows exactly twice as fast as the degree whenever a matrix block is present.

\section{Recovering the block sizes}

The isomorphism of Theorem~\ref{jets:exact} has a limitation. Passing to the quotient by $I^\infty$ need not make projection onto all jets of order $2d$ surjective. A more precise version of the free product argument explains the loss.

{\samepage
\begin{proposition}\label{jets:mixed}
In the setting of Theorem~\ref{julien:finite}, let $B=F(G)$ and $d,r\ge0$. Work over a splitting field and omit all scalar blocks. For block $i$ let $h_{is}$ be the dimension in order $s$ in Theorem~\ref{jets:exact}. The dimension of the image of $C_d$ in $B/I^{r+1}$ equals $1$ plus the sum of
$$\prod_{j=1}^l h_{i_j s_j}$$
over nonempty lists $i_1,\ldots,i_l$ with adjacent indices distinct and $s_j\ge1$ satisfying
$$\sum_j s_j\le r,\qquad \sum_j \left\lceil s_j/2\right\rceil\le d$$
In particular at $r=2$, $d=1$ the codimension is $\sum_{i\ne j}(n_i^2-1)(n_j^2-1)$ for the matrix sizes $n_i$.
\end{proposition}
\par}

\begin{proof}
In each block let $K_i$ be the augmentation ideal and $C_e^{(i)}$ the coefficient space of degree at most $e$. Choose a basis for each layer $K_i^s/K_i^{s+1}$ and lift it into $K_i^s\cap C_{\lceil s/2\rceil}^{(i)}$ by Theorem~\ref{jets:exact}. The lifts through order $2e$, including the scalar, form a basis for $C_e^{(i)}$ by the same theorem and triangularity. The lifts of orders at least $s$ span $K_i^s$, by expansion in a sufficiently large $C_e^{(i)}$ and reduction modulo $K_i^s$.

Use these lifts in the alternating tensor description of Theorem~\ref{julien:blocks}. The filtration by augmentation powers is now given by the sum of the orders. The coefficient filtration is given by the sum of the degrees, because multiplication within one factor is filtered and each basis tensor is realized by a product of the selected degrees. Quotienting retains exactly the tensors specified. At order $2$ the missing terms are the tensors of $2$ first-order classes from distinct blocks, counted in both orders.
\end{proof}

For $M_2(F)\oplus M_2(F)$ the deficit is $18$. The program \texttt{jets.py} compares the $2$ parity counts with the cubic generating function and checks the mixed dimensions by enumeration of alternating lists.

We can now count the jets of a given order without restricting the coefficient degree. The answer depends on just $2$ integers.

{\samepage
\begin{proposition}
Let $A$ be a semisimple algebra over a field $F$ of characteristic $0$, and put $G=G^+(A)$ and $B=F(G)$. Over a splitting field let $k$ count the matrix blocks of size $n_i\ge2$, and put $m=\sum_{n_i\ge2}(n_i^2-1)$. Then
$$\sum_{s\ge0}\dim(I^s/I^{s+1})t^s =\frac{1}{1-mt+mt^2-kt^3},\qquad I=\ker\varepsilon_B$$
For $k\ge2$ the projection $C_d\to B/I^{r+1}$ is surjective exactly for $r\le d$.
\end{proposition}
\par}

\begin{proof}
Extension of scalars preserves the dimensions, and passage to the quotient by $I^\infty$ preserves every finite jet. Let $P$ denote the series on the left and $P_i$ the series for block $i$. Write $D_i$ for the series counting nonempty alternating tensors ending in block $i$, graded by their total order. There is no bound on coefficient degree here. The basis in Proposition~\ref{jets:mixed} gives
$$P=1+\sum_i D_i,\qquad D_i=(P-D_i)(P_i-1)$$
Hence $D_i/P=1-1/P_i$. Dividing the first identity by $P$ and using Theorem~\ref{jets:exact} gives the claimed cubic. Scalar blocks contribute nothing. In particular $P=1$ when $k=0$.

For $r\le d$ each tensor of order at most $r$ satisfies the degree bound since $\lceil s/2\rceil\le s$ for every positive $s$. For $r>d$ choose $2$ different nonscalar blocks. An alternating product of $d+1$ nonzero first-order classes in these blocks contributes in order $d+1$ and requires coefficient degree $d+1$. Thus the projection misses the corresponding basis element.
\end{proof}

The dimensions alone can therefore miss even the sizes of the simple summands.

{\samepage
\begin{example}
The algebras $M_2(F)\oplus M_{11}(F)$ and $M_5(F)\oplus M_{10}(F)$ have the same dimension $125$. Each has $k=2$ and $m=123$. All their spaces of distributions of bounded order therefore have the same dimensions. The order-one Lie brackets distinguish the $2$ algebras. Indeed, derivations preserve each summand and are inner there, so their split Lie algebras have simple ideals of dimensions $3,120$ and $24,99$ respectively. The simplicity here also follows directly by bracketing with a diagonal matrix with distinct nonzero root values. A nonzero ideal in $\mathfrak{sl}_n$ must contain an off-diagonal matrix unit by this operation and interpolation, first bracketing a nonscalar diagonal element with a matrix unit if necessary. Bracketing with the opposite unit then gives a diagonal difference, from which brackets with the remaining units generate $\mathfrak{sl}_n$.
\end{example}
\par}

The loss of information in the cubic disappears if we retain how the jets were reached. In fact it suffices to keep just one codimension for each order. The calculation is a specialization of the generating function for words without equal adjacent letters, also called Smirnov words \cite{FS}.

{\samepage
\begin{theorem}\label{jets:inverse}
In the notation of Proposition~\ref{jets:mixed} let $b_r$ be the codimension of the image of $C_{r-1}$ in $B/I^{r+1}$ for $r\ge1$. Put $m_i=n_i^2-1$ for the nonscalar geometric blocks, counted with repetition. Then
$$1+\sum_{r\ge1}b_r z^r=\left(1-\sum_{i=1}^k\frac{m_i z}{1+m_i z}\right)^{-1}$$
The jet dimensions through order $3$ and $b_1,\ldots,b_k$ determine the multiset of all nonscalar geometric block sizes. Alternatively $b_1,\ldots,b_{2u}$ alone suffice whenever there are at most $u$ distinct nonscalar sizes. Knowing $\dim_F A$ as well recovers the number of scalar blocks.
\end{theorem}
\par}

\begin{proof}
A tensor is missed precisely if its order is $r$ and its degree is $r$. Equality of these $2$ sums forces every order to be $1$. This leaves the words of length $r$ with neighboring indices distinct and weight $\prod_j m_{i_j}$. If $D$ is their series including the empty word and $D_i$ counts those ending in $i$, then $D_i=m_i z(D-D_i)$. Summing gives the formula. In particular
$$[z^j](1-D^{-1})=(-1)^{j-1}\sum_i m_i^j\qquad(j\ge1)$$
The cubic for the unrestricted layers gives $k$ by inverting the series through degree $3$. Newton's identities over the rationals then give $\prod_i(X-m_i)$ including multiplicities. The empty product corresponds to $k=0$.

For the second bound compare $2$ possible lists. The difference of their series $1-D^{-1}$ has a common denominator of degree at most $2u$ with constant term $1$, and numerator of degree at most $2u$. Thus equality through order $2u$ implies equality of the rational functions. Each distinct $m$ gives a pole at $-1/m$ and the residue is minus its multiplicity divided by $m$. This recovers the list even without knowing $k$. Finally subtract $\sum_i(m_i+1)$ from $\dim_F A$.
\end{proof}

For the preceding pair the second codimensions are $720$ and $4752$. No codimension in this test sees scalar summands, nor does the test distinguish $2$ forms of the same split algebra. The program \texttt{recover.py} checks the inversion from alternating words, including repeated sizes.

Can we tell when to stop, without knowing how many sizes occur? The answer uses the positivity of the block weights. Write $a_m$ for the multiplicity of a distinct positive weight $m$ and put $D=1+\sum_{j\ge1}b_jz^j$.

{\samepage
\begin{corollary}\label{jets:stop}
Set
$$P_j=(-1)^{j-1}[z^j](1-D^{-1}),\qquad H_s=(P_{i+j+1})_{0\le i,j<s}$$
for $j,s\ge1$. If there are $u$ distinct nonscalar sizes, the first singular matrix is $H_{u+1}$. Its kernel determines the sizes, and the first $u$ power sums then give the multiplicities. In particular the procedure stops after reading $2u+1$ codimensions.
\end{corollary}
\par}

\begin{proof}
For $Q(X)=\sum_{i<s}q_i X^i$ with real coefficients we have
$$q^tH_sq=\sum_m a_m m Q(m)^2$$
by the power sum formula. Thus the kernel consists of the polynomials of degree below $s$ vanishing at every weight. At the first singular step its monic generator is $\prod_m(X-m)$. The roots give the sizes $\sqrt{m+1}$. The equations $P_j=\sum_m m^{j-1}(m a_m)$ for $1\le j\le u$ have an invertible Vandermonde matrix. With no nonscalar block the first matrix is zero and the generator is $1$.
\end{proof}

The extra codimension pays for the stopping test. For a known bound the preceding rational function argument saves this last step. The program \texttt{hankel.py} checks the first singular order, including for repeated weights.

\section{Derivations and quaternions}

Here is a small example of the arithmetic information carried by distributions. Consider the $2$ rational algebras
$$M_2(\mathbb Q),\qquad D=(-1,-1)_{\mathbb Q}$$
Their quantum automorphism groups both become $PO_2^+$ over $\mathbb C$. Over $\mathbb Q$ the distributions separate the functions in both cases, with the same dimensions in every coefficient degree. Can we still tell the $2$ groups apart by differentiating at the identity?

Put $G=G^+(A)$ and let $\mathfrak g_A$ be the space of distributions of order at most $1$ on $F(G)$ vanishing at $1$. Thus its elements satisfy
$$f(xy)=\varepsilon(x)f(y)+f(x)\varepsilon(y)$$
They are the primitive elements of the distribution algebra. Their convolution commutator is again primitive, giving $\mathfrak g_A$ its Lie bracket. The bracket can distinguish Lie algebras of the same dimension.

More generally denote by $\mathfrak d(B)$ the space of first derivatives vanishing at $1$ on any Hopf algebra $B$, so $\mathfrak g_A=\mathfrak d(F(G))$. To see the bracket directly, write $\Delta x=\sum x_1\otimes x_2$. In $(f*g)(xy)=\sum f(x_1y_1)g(x_2y_2)$ the $2$ mixed terms are $f(x)g(y)$ and $g(x)f(y)$. They cancel upon subtraction of $g*f$. Equivalently, $\mathfrak d(B)$ is the dual of $I/I^2$ with the bracket induced by the antisymmetric part of the coproduct.

{\samepage
\begin{proposition}\label{der:ident}
For every finite dimensional semisimple algebra $A$ over a field $F$ of characteristic $0$, the map
$$\mathfrak g_A\to Der_F(A),\qquad f\mapsto ({id}\otimes f)\alpha$$
is an isomorphism of Lie algebras. After splitting $A$ into matrix blocks of sizes $n_i$, this Lie algebra is the direct sum of the $\mathfrak{sl}_{n_i}$, with zero summands for $n_i=1$.
\end{proposition}
\par}

\begin{proof}
For any semisimple $A$ as above the map $f\to({id}\otimes f)\alpha$ identifies $\mathfrak g_A$ with $Der_F(A)$. Indeed the primitive identity gives the Leibniz rule, coassociativity gives compatibility with brackets, and the coaction coefficients generate. Conversely a derivation $T$ gives the automorphism $1+tT$ over $F[t]/(t^2)$. It preserves the regular trace by conjugacy of left multiplications. Substitution in the universal coaction relations therefore gives an algebra map $\varepsilon+tf$ into the dual numbers, and its linear term has the required property.

A derivation kills each central idempotent $e$, since $D(e)=2eD(e)$ and $1-2e$ is invertible. Hence over a splitting field it suffices to treat one matrix block. For a derivation $D$ of $M_n$ put $X=\sum_k D(e_{k1})e_{1k}$. The Leibniz rule applied to $e_{ij}e_{k1}$ yields $[X,e_{ij}]=D(e_{ij})$. Subtracting ${Tr}(X)1/n$ produces the unique trace $0$ choice. Extension of scalars commutes with the derivation equations, proving the result.
\end{proof}

For a central simple algebra $A$ the same argument gives the canonical description $\mathfrak g_A=\mathfrak{sl}_1(A)$, the space of reduced trace $0$ elements with the commutator. Indeed the commutator map to derivations becomes an isomorphism after splitting. We can now address the opening example.

{\samepage
\begin{proposition}
Over a field of characteristic $0$, for every quaternion algebra $A$, split or not, the Lie algebra $\mathfrak g_A$ determines $A$. More precisely, with $\kappa$ the Killing form of $\mathfrak g_A$, the product on $F\oplus\mathfrak g_A$ is given on the second summand by
$$xy=\frac{\kappa(x,y)}{8}\,1+\frac{[x,y]}{2}$$
and by the usual scalar multiplication on the first.
\end{proposition}
\par}

\begin{proof}
For a quaternion algebra the map $x\to[x,\,\cdot\,]$ identifies the reduced trace $0$ subspace with the derivations. This can be checked after splitting, where the derivations of $M_2$ are inner. On traceless matrices the Cayley-Hamilton identity and polarization give the first of the formulas
$$xy+yx={Tr}(xy)1,\qquad \kappa(x,y)=4\,{Tr}(xy)$$
For the second take the trace of $(L_x-R_x)(L_y-R_y)$ on $M_2$, where $R_x$ denotes right multiplication. The $2$ mixed terms have trace $0$ and the scalar line contributes zero. Combining the identities gives the stated product, which descends since all its operations are defined over $F$.
\end{proof}

In the basis $i,j,ij$ for $A=(a,b)_F$ the matrix of the Killing form is $8\,{diag}(a,b,-ab)$. Thus for Hamilton's quaternions it is negative definite at the real place. For $M_2(\mathbb Q)$ the nonzero traceless matrix $e_{12}$ is isotropic. The distinction is already visible in the Lie algebra of first derivatives. This is the degree $2$ instance of the same scalar and traceless decomposition that enters Mrozinski's reconstruction.

For larger degrees there is an ambiguity which comes from the order of multiplication. We give the argument, including the normalization of the symmetric product.

{\samepage
\begin{lemma}\label{lie:sign}
For central simple algebras $A,A'$ of the same degree $N\ge3$ in characteristic $0$, a Lie isomorphism
$$T:\mathfrak{sl}_1(A)\to\mathfrak{sl}_1(A')$$
extends to an algebra isomorphism on adjoining the unit, or $-T$ extends to an algebra anti-isomorphism.
\end{lemma}
\par}

\begin{proof}
On the traceless subspace $\mathfrak g=\mathfrak{sl}_1(A)$ put
$$b(X,Y)=tr(XY),\qquad J(X,Y)=\frac{XY+YX}{2}-b(X,Y)1$$
The Killing form is $2N^2b$, by taking the trace of $(L_X-R_X)(L_Y-R_Y)$ after splitting. Hence the isomorphism preserves $b$.

Every symmetric adjoint-equivariant bilinear map to $\mathfrak g$ is a scalar multiple of $J$. Indeed, after splitting over the algebraic closure, its quadratic map is equivariant under elementary unipotents by exponentiating their nilpotent adjoint actions, hence under conjugation. On traceless diagonal matrices its values are diagonal by torus invariance. Permuting coordinates shows that entry $i$ is a combination of $x_i^2$ and $\sum_j x_j^2$, since $\sum_j x_j=0$. Trace $0$ fixes their ratio. Matrices with distinct eigenvalues are dense, and polarization finishes the claim.

Transport the product along $T$. This changes $J$ to $\lambda J$ for some scalar $\lambda$. On commuting traceless diagonal matrices associativity gives
$$J(J(X,Y),Z)-J(X,J(Y,Z))=b(Y,Z)X-b(X,Y)Z$$
The right side can be nonzero since the diagonal trace $0$ space has dimension at least $2$ and $b$ is nondegenerate there. On the image the elements still commute, so comparison gives $\lambda^2=1$. Now use
$$XY=b(X,Y)1+J(X,Y)+[X,Y]/2$$
For $\lambda=1$ the extension of $T$ preserves products. For $\lambda=-1$ the extension of $-T$ reverses them.
\end{proof}

\section{Second derivatives and easiness}

How many derivatives do we need to recognize an intertwiner? Take $G=G^+(A)$ for a central simple algebra $A$ of degree $N$ over a field $F$ of characteristic $0$. Put $B=F(G)$, $I=\ker\varepsilon$ and let $q_r:B\to R_r=B/I^{r+1}$ be the projection. For $k\ge0$ denote by $\alpha_k$ the coaction on $A^{\otimes k}$, using the product of the coefficients in the order of the tensor factors. We take $A^{\otimes0}=F$ with the trivial coaction.

{\samepage
\begin{definition}
A linear map $T:A^{\otimes k}\to A^{\otimes l}$ intertwines to order $r$ when
$$(T\otimes id)(id\otimes q_r)\alpha_k=(id\otimes q_r)\alpha_l T$$
We denote the space of these maps by $Hom_r(k,l)$. An algebra map $\pi:B\to R$ is inner faithful if its kernel contains no nonzero Hopf ideal, as in \cite{images}.
\end{definition}
\par}

The equation makes sense because $R_r$ has a product. In particular we can compute it using only $(id\otimes q_r)\alpha$. For $r=0$ every map works. For $r=1$ the equation says that $T$ intertwines the actions of $Der_F(A)$ on the $2$ tensor powers, by Proposition~\ref{der:ident}. For example the flip passes this test, since a derivation acts on a tensor square by $D\otimes id+id\otimes D$.

{\samepage
\begin{lemma}\label{inner:criterion}
If $\pi:B\to R$ is inner faithful, then a linear map between finite dimensional comodules is an intertwiner as soon as its intertwining equation holds after applying $\pi$.
\end{lemma}
\par}

\begin{proof}
Let $u,v$ be the $2$ coaction matrices. Write $M=Tu-vT$. The ideal generated by the entries of $M$ is a Hopf ideal. Indeed
$$\Delta M_{ij}=\sum_a M_{ia}\otimes u_{aj}+\sum_b v_{ib}\otimes M_{bj},\qquad S(M)=-v^{-1}Mu^{-1}$$
where $S$ acts entry by entry. The counit kills $M$. If $\pi(M)=0$, inner faithfulness gives $M=0$.
\end{proof}

We recall the projective maximality result of \cite{threefold} over $\mathbb C$. For $N\ge3$ the only compact quantum groups in the interval from $PU_N$ to $PO_N^+$ are its endpoints. Here $PU_N$ acts by conjugation on matrices. In particular its action is the full classical one. To pass to an arbitrary field of characteristic $0$ we use a diagonal coaction.

{\samepage
\begin{lemma}\label{inner:diagonal}
Let $A=M_N(F)$ with $N\ge3$. Take elements $g_1,\ldots,g_N$ in a group and let $\Gamma$ be the subgroup generated by the $g_i g_j^{-1}$. If $\Gamma$ is nonabelian, the only Hopf ideal $D\subset I^2$ killed by the restriction
$$p:B\to F[\Gamma],\qquad (id\otimes p)\alpha(e_{ij})=e_{ij}\otimes g_i g_j^{-1}$$
is $D=0$.
\end{lemma}
\par}

\begin{proof}
The formula preserves the product, unit and trace. The weights are group-like, so it defines a coaction and gives the indicated surjective Hopf map.

First take $F=\mathbb C$. Any Hopf ideal $D\subset I^2$ vanishes on $PU_N$. Indeed every first derivative kills $D$, hence so do its convolution powers by the coideal condition. For a skew-Hermitian $X$ the derivative corresponding to $[X,\,\cdot\,]$ has convolution exponential at $t$ given by evaluation at conjugation by $\exp(tX)$. This follows on each tensor power by exponentiating its infinitesimal action. Its coefficients span $B$ as the tensor power varies, and each unitary is an exponential.

The restrictions to $PU_N$ and to the group algebra are $*$-maps for the usual involution on $M_N(\mathbb C)$. Hence $D+D^*$ is still in both kernels. It is a Hopf $*$-ideal since $S^2=id$. The compact quantum subgroup defined by this ideal contains $PU_N$ and has a noncommutative quotient of its function algebra, namely $\mathbb C[\Gamma]$. Projective maximality forces this subgroup to be $PO_N^+$. Thus $D+D^*=0$.

For arbitrary $F$, suppose that $D$ contains a nonzero element of $C_d$. This coefficient space is a finite dimensional subcoalgebra stable under $S$, since the trace pairing expresses the inverse matrix linearly in its entries. The kernel $D\cap C_d$ of the restricted coalgebra map to $B/D$ is a coideal stable under $S$. The space $C_d$, its structure maps, the subspace $I^2\cap C_d$ and the map $p$ are defined over $\mathbb Q$. For $p$ only the equalities among finitely many group words matter.

Take a basis of $D\cap C_d$ in a fixed $\mathbb Q$-defined basis of $C_d$, and let $L$ be the field generated over $\mathbb Q$ by its entries. The coideal condition, antipode stability and inclusion in both kernels hold over $L$ by linear algebra. Embedding this finitely generated field in $\mathbb C$ gives a nonzero coideal generating a Hopf ideal in $I^2\cap\ker p$ over $\mathbb C$. This contradicts the first part.
\end{proof}

We can test the diagonal restriction using ordinary $3$ by $3$ matrices. Let $E_{ij}$ be their matrix units and put
$$R=F1+FE_{12}+FE_{23}+FE_{13},\qquad P=1+E_{12},\qquad Q=1+E_{23}$$
The strict upper triangular ideal has cube zero, while $PQ-QP=E_{13}$. Thus multiplication can detect a commutator even when all products of $3$ strictly upper triangular matrices vanish.

{\samepage
\begin{theorem}\label{inner:two}
Let $A$ be central simple over $F$ of characteristic $0$. For $G=G^+(A)$ the map $q_2:F(G)\to F(G)/I^3$ is inner faithful. In particular
$$Hom_2(k,l)=Hom_G(A^{\otimes k},A^{\otimes l})$$
for all $k,l\ge0$. The least order working for all these spaces is $2$ for $N\ge3$, $1$ for $N=2$ and $0$ for $N=1$.
\end{theorem}
\par}

\begin{proof}
An extension to a splitting field preserves augmentation powers and carries a nonzero Hopf ideal to a nonzero Hopf ideal. We can therefore start with $M_N(F)$. For $N\ge3$ take $g_1=P$, $g_2=Q$ and $g_i=1$ for $i\ge3$ in Lemma~\ref{inner:diagonal}. The resulting $\Gamma$ is the nonabelian group of matrices generated by $P,Q$. The composite
$$B\ \xrightarrow{p}\ F[\Gamma]\ \longrightarrow\ R$$
sends $I$ into the strict upper triangular ideal, so it kills $I^3$. For a Hopf ideal $D\subset I^3$ the image $p(D)$ is a Hopf ideal. In the quotient of $F[\Gamma]$ by $p(D)$ the group elements still have distinct images, because their matrices in $R$ are distinct. Distinct group-like elements are linearly independent. Thus $p(D)=0$ and the lemma gives $D=0$.

At $N=2$ the split algebra is commutative on the quantum group side. Indeed over $\mathbb C$ the restriction of functions from $PO_2^+$ to $PU_2$ takes the trace zero comodule to the defining representation of $SO_3$. The identical fusion rules identify the successive simple comodules and their coefficient spaces, giving an isomorphism. Commutativity descends from $\mathbb C$ to $\mathbb Q$ and extends to $F$. The first derivative argument in the proof of Lemma~\ref{inner:diagonal} now gives inner faithfulness of $q_1$ over $\mathbb C$, and the finite dimensional coideal argument there gives the same conclusion over $F$. At $N=1$ the group is trivial.

Lemma~\ref{inner:criterion} proves the assertion about intertwiners. Order $0$ fails for $N\ge2$ because the coaction is nontrivial. For $N\ge3$ the flip on $A\otimes A$ intertwines to order $1$. A genuine flip intertwiner would force all coaction coefficients to commute, which is impossible by the matrix test after splitting.
\end{proof}

The difference is visible even on a product. In $M_N(F)$ with $N\ge3$ take $x=e_{32}$, $y=e_{13}$. For the reversed multiplication $x\otimes y\mapsto yx$ the input and output weights in the test above are
$$Q^{-1}P,\qquad PQ^{-1}$$
since $yx=e_{12}$. Their difference is $E_{13}$. The usual multiplication always intertwines, whereas the reversed one first fails at order $2$.

{\samepage
\begin{corollary}\label{inner:cat}
For $N\ge2$ a basis of $Hom_2(s,0)$ over $F$ is given by the forms
$$T_\pi(x_1,\ldots,x_s)=\prod_{V\in\pi}tr\left(\prod_{i\in V}^{\to}x_i\right),\qquad \pi\in NC(s)$$
where $NC(s)$ consists of the noncrossing partitions of $1,\ldots,s$ and the products within blocks are taken in increasing order. The dimension of $Hom_2(k,l)$ is the Catalan number
$$\frac{1}{s+1}\binom{2s}{s},\qquad s=k+l$$
Thus the same order detects all the intertwiner spaces, independently of the number of tensor factors.
\end{corollary}
\par}

\begin{proof}
Theorem~\ref{inner:two} reduces the computation to the actual intertwiners. The trace form identifies $A$ with its dual. Moving the $l$ output legs, in reverse order, to the input therefore reduces the calculation to invariant forms on $s=k+l$ copies of $A$.

After splitting, the coaction on $M_N$ has matrix $a^{\otimes2}$ for the defining matrix $a$ of $O_N^+$. The even coefficient algebra embeds in $F(O_N^+)$. Thus the invariant forms are those on $2s$ copies of the defining space, with basis the contractions given by noncrossing pairings, by the orthogonal tensor category in \cite{GL,OB}.

To identify them over $F$, put $x_i=e_{a_i b_i}$ and place the $2s$ indices in the order $a_1,b_1,\ldots,a_s,b_s$. For a block $V=\{i_1<\ldots<i_r\}$ the trace factor is
$$tr(x_{i_1}\ldots x_{i_r})=\frac{1}{N}\prod_{j=1}^r\delta_{b_{i_j}a_{i_{j+1}}},\qquad i_{r+1}=i_1$$
including the case $r=1$. Thus each block joins the second index of a point to the first index of its successor. These pairs do not cross, since one can draw them along the boundaries of disjoint small neighborhoods of the blocks. Contracting the adjacent pairs of positions $(a_i,b_i)$ back to points recovers the blocks as connected components. This gives an injection and both sets have size $\binom{2s}{s}/(s+1)$ by the Catalan recurrence. The trace forms therefore give the full basis after splitting, up to nonzero powers of $N$. Since they are defined over $F$, the basis descends.
\end{proof}

For example, the program \texttt{order2.py} gives $6$ first-order invariants in $M_3(\mathbb Q)^{\otimes3}$ and $5$ at order $2$. One can see the loss of a dimension by comparing $tr(xyz)$ and $tr(xzy)$. Both forms are invariant under conjugation. The first is a composite of multiplication and trace. If the second were invariant, nondegeneracy of the trace pairing would make reversed multiplication equivariant as well.

How large an algebra do we actually need for this test? By Theorem~\ref{jets:exact} the dimension of $R_2$ is $1+(N^2-1)^2$. For $N=4$ this is $226$. We can do the same test with $4$ coordinates, even over a field where there are no matrix units in $A$.

{\samepage
\begin{lemma}\label{inner:generic}
For a central simple algebra $A$ of degree $N\ge2$ in characteristic $0$ we can choose $X,Z\in A$ with $X$ having $N$ distinct eigenvalues after splitting, such that
$$W_r=(ad\,X)^r Z,\qquad 1\le r\le N(N-1)$$
together with the brackets $[W_r,W_s]$ span $\mathfrak{sl}_1(A)$ over $F$.
\end{lemma}
\par}

\begin{proof}
Over a splitting field take $X$ diagonal with entries $2^i$, $1\le i\le N$, and $Z$ with every entry equal to $1$. All ordered differences $2^i-2^j$ with $i\ne j$ are distinct. Indeed their signs and the largest powers of $2$ dividing them determine the smaller index, and the difference then determines the other one. In particular
$$W_r=\sum_{i\ne j}(2^i-2^j)^r e_{ij}$$
and the Vandermonde determinant gives all off-diagonal matrix units. Their brackets give the diagonal differences.

In a fixed $F$-basis the spanning condition is the nonvanishing of some minor of size $N^2-1$. Multiply a minor which works in the split example by the discriminant of the reduced characteristic polynomial of $X$. This is a nonzero polynomial over $F$, and $F$ is infinite. Hence there is a choice over $F$ itself.
\end{proof}

In a triangular matrix the first superdiagonal can carry ordinary derivatives. The corner in position $(1,3)$ has room for both a second derivative and an extra first derivative.

{\samepage
\begin{theorem}\label{inner:small}
For $A$ central simple of degree $N\ge3$ in characteristic $0$ there is an inner faithful algebra map
$$F(G^+(A))\longrightarrow R_2\longrightarrow F1+FE_{12}+FE_{23}+FE_{13}$$
onto the displayed $4$-dimensional algebra. Among quotients of $R_2$ giving an inner faithful map the smallest possible dimension is $4$ for $N\ge3$, $3$ for $N=2$ and $1$ for $N=1$.
\end{theorem}
\par}

\begin{proof}
Choose $X,Z$ as in Lemma~\ref{inner:generic}, put $Y=X^2$ and form the matrix
$$U=\begin{pmatrix}1&X&Z\\0&1&Y\\0&0&1\end{pmatrix}\in A\otimes R$$
Conjugating $a\otimes1$ by $U$ gives equal diagonal entries $a$ and upper entries
$$[X,a],\qquad [Y,a],\qquad aXY-XaY+[Z,a]$$
in positions $(1,2),(2,3),(1,3)$ respectively. The trace of the last entry vanishes since $XY=YX$. The coefficient matrix of this linear action on $A$ reduces to the identity modulo the strictly upper triangular ideal, so is invertible. It preserves the product, unit and trace. The presentation of $B$ gives an algebra map $\pi:B\to R$ by $(id\otimes\pi)\alpha(a)=U(a\otimes1)U^{-1}$. Its diagonal is the counit, so it kills $I^3$.

Write $d_X$ for the first derivative corresponding to $ad\,X$, and similarly for $Y,Z$. The entries of $\pi$ above the diagonal are $d_X,d_Y,D$, with
$$D(bc)=\varepsilon(b)D(c)+d_X(b)d_Y(c)+D(b)\varepsilon(c)$$
for $b,c\in B$. Since $1,X,X^2$ are independent for $N\ge3$, the functionals $d_X,d_Y$ are independent. Thus $\pi(I)$ maps onto the first superdiagonal. Multiplying lifts of its $2$ matrix units gives $E_{13}$, proving surjectivity.

Let $J$ be a Hopf ideal killed by $\pi$. Its annihilator in $B^*$ is closed under convolution. We claim that the convolution commutator satisfies
$$[d_X,D]=d_{[X,Z]}$$
Indeed the product rule for $D$ gives a primitive commutator, since the extra terms are $[d_X,d_X]\otimes d_Y+d_X\otimes[d_X,d_Y]=0$. On $A$ the operator $a\mapsto aXY-XaY$ commutes with $ad\,X$. The remaining commutator is $[ad\,X,ad\,Z]=ad\,[X,Z]$. This proves the claim on generators and hence everywhere by primitivity.

Iterating gives $d_{W_r}$ in the annihilator of $J$, and taking brackets gives all first derivatives by the lemma. Thus $J\subset I^2$. In particular $d_Z$ kills $J$, so we may subtract $d_Z$ from $D$. This gives the same matrix construction with $Z=0$, still killing $J$.

Now split $A$ and diagonalize $X$, with distinct eigenvalues $x_i$. The new $U$ is diagonal in the $A$ leg, with weights
$$g_i=1+x_iE_{12}+x_i^2E_{23}$$
in the other leg. On $e_{ij}$ the weight is $g_i g_j^{-1}$. The difference of the $2$ ordered products of $g_1g_3^{-1}$ and $g_2g_3^{-1}$ is
$$ (x_1-x_3)(x_2-x_3)(x_2-x_1)E_{13}$$
which is nonzero. As in Theorem~\ref{inner:two}, distinct group elements remain distinct in this matrix representation. Thus $J$ is killed by the restriction to the group algebra, and Lemma~\ref{inner:diagonal} gives $J=0$ after splitting, hence over $F$.

Every nonzero quotient of $R_2$ is local, with residue field $F$ and radical $M$ satisfying $M^3=0$. If its dimension is at most $3$, either $M^2=0$ or $M/M^2$ has dimension $1$ and one lift generates the algebra. Both cases give a commutative quotient. For $N\ge3$ the nonzero Hopf ideal generated by commutators would be killed, proving the lower bound.

For $N=2$ choose $X,Z$ by the lemma. They generate the Lie algebra modulo scalars by taking brackets. Map $b$ to
$$\varepsilon(b)1+d_X(b)E_{12}+d_Z(b)E_{13}$$
in the algebra with square-zero radical spanned by $E_{12},E_{13}$. These derivatives are independent and any Hopf ideal killed by them and the counit lies in $I^2$ by taking brackets. We proved that $q_1$ is inner faithful in this case. A quotient of dimension at most $2$ can retain at most one derivative. If the derivative is nonzero, its action on $W_A$ commutes with itself and is nonscalar. Indeed, it is a nonzero inner derivation and its operator trace vanishes by the equality of the traces of left and right multiplication. This contradicts Lemma~\ref{inner:criterion} and the absolute simplicity of $W_A$. The counit alone imposes no intertwining condition. For $N=1$ we have $B=F$.
\end{proof}

The program \texttt{triangle.py} checks the split choice in Lemma~\ref{inner:generic} for $3\le N\le6$. The map into triangular matrices keeps enough information to test tensor equations by repeated multiplication. Recovering a single arbitrary function by one application of a distribution is a different problem, with the sharp order $2d$ in degree $d$.

\section{The algebra of second derivatives}

Suppose we are given just the algebra of second-order jets. We forget the coproduct of $B$, the coaction on $A$ and even the augmentation. Can we recognize the original algebra $A$? The dimension count leaves this question open, since it is the same for all forms of a given degree.

Let $A$ be central simple of degree $N\ge2$ in characteristic $0$ and write $R_2(A)=B/I^3$ for $B=F(G^+(A))$. The radical $M$ of this local algebra is $I/I^3$. Thus the spaces
$$V=M/M^2=I/I^2,\qquad W=M^2=I^2/I^3$$
and the surjective multiplication $\mu:V\otimes V\to W$ are intrinsic. Conversely, after a linear splitting of $M\to V$, the product on $F\oplus V\oplus W$ is
$$(a,x,u)(b,y,v)=(ab,ay+bx,av+bu+\mu(x\otimes y))$$
since $M^3=0$. In particular the entire question concerns this single bilinear map.

{\samepage
\begin{theorem}\label{jet:symbol}
Identify $V^*$ with $\mathfrak g=\mathfrak{sl}_1(A)$ by $X\mapsto d_X$. Let $\beta:\mathfrak g\otimes\mathfrak g\to\mathfrak g$ denote the Lie bracket. We have
$$\mu^*(W^*)=\ker\beta$$
inside $\mathfrak g\otimes\mathfrak g$. Equivalently, the quadratic relations are the image of the dual bracket $\beta^*$.
\end{theorem}
\par}

\begin{proof}
Extend $\lambda\in W^*$ linearly to $R_2(A)$ with $\lambda(1)=0$. Write $\mu^*(\lambda)=\sum_i X_i\otimes Y_i$ and put $P=(id\otimes\lambda q_2)\alpha$. Subtract $x\otimes1$ from $\alpha(x)$ and $y\otimes1$ from $\alpha(y)$, multiply and apply $id\otimes\lambda q_2$. We obtain
$$P(xy)-P(x)y-xP(y)=\sum_i[X_i,x][Y_i,y]$$
for $x,y\in A$. Only the linear parts of the $2$ differences enter on the right, since $I^3$ is killed.

We have $tr(P(x))=0$ by trace preservation. Interchange $x,y$ and subtract the traces of the $2$ identities. The terms involving $P$ cancel by cyclicity. For each summand the trace difference is
$$tr([X,x][Y,y]-[X,y][Y,x])=tr([X,Y][x,y])$$
by moving the first commutator across the trace and using Jacobi. Thus $\sum_i[X_i,Y_i]$ is orthogonal to all commutators. These span the traceless subspace, as one sees on matrix units after splitting, and the trace pairing there is nondegenerate. This proves inclusion in $\ker\beta$.

Put $m=N^2-1$. The bracket is onto, and Theorem~\ref{jets:exact} gives
$$\dim W=h_2=m^2-m=\dim\ker\beta$$
Since $\mu$ is onto, this proves equality. Taking annihilators gives the assertion about the relations.
\end{proof}

The program \texttt{order2.py} checks this calculation on matrix units. The dimensions of the spaces $\mu^*(W^*)$ at $N=2,3,4$ are $6,56,210$. At $N=2$ the kernel is just the symmetric tensors. At $N=3$ there are $36$ symmetric dimensions and $20$ additional alternating dimensions.

The theorem recovers the kernel of the bracket, but its target is still missing. Indeed the multiplication gives a map from $V^*\otimes V^*$ to a quotient of dimension $m$, with no identification of that quotient with $V^*$. We can find such an identification up to scalar by imposing Jacobi. The resulting rigidity is related to the commutativity preservers of Bre\v{s}ar \cite{bresar}. Here we give a direct argument.

{\samepage
\begin{lemma}\label{jet:jacobi}
Let $\mathfrak g=\mathfrak{sl}_1(A)$ with $N\ge3$. If an endomorphism $D$ of $\mathfrak g$ satisfies
$$[D[x,y],z]+[D[y,z],x]+[D[z,x],y]=0$$
for all $x,y,z\in\mathfrak g$, then $D$ is scalar.
\end{lemma}
\par}

\begin{proof}
The equations are linear over $F$, so work after splitting. For a traceless diagonal matrix $h$ put $\alpha_{ij}(h)=h_i-h_j$. Applying the equation to $h,k,e_{ij}$ with $k$ diagonal gives
$$\alpha_{ij}(h)[k,De_{ij}]=\alpha_{ij}(k)[h,De_{ij}]$$
Only the roots $\pm\alpha_{ij}$ are proportional to $\alpha_{ij}$. Thus for $i\ne j$ we can write
$$De_{ij}=a_{ij}e_{ij}+b_{ij}e_{ji}+H_{ij}$$
with $H_{ij}$ traceless diagonal.

Take distinct $i,j,k$ and use $h,e_{ij},e_{jk}$. With $s=h_i-h_j$ and $t=h_j-h_k$ we obtain
$$s[De_{ij},e_{jk}]+[De_{ik},h]-t[De_{jk},e_{ij}]=0$$
The coefficients of $e_{ik}$ and $e_{ki}$ are $s a_{ij}+t a_{jk}-(s+t)a_{ik}$ and $(s+t)b_{ik}$. Since $s,t$ vary independently, $a_{ij}=a_{jk}=a_{ik}$ and $b_{ik}=0$. Permuting the indices shows that all the $a_{ij}$ have the same value $a$.

The coefficients of $e_{jk}$ and $e_{ij}$ give $[H_{ij},e_{jk}]=[H_{jk},e_{ij}]=0$. Thus for each $H_{ij}$ both entries at $i,j$ agree with every entry outside this pair. Hence $H_{ij}=0$.

Subtract $a\,id$ from $D$. The resulting map $D_0$ vanishes on all off-diagonal matrix units. Apply the equation to $e_{ij},e_{ji},z$, with $z$ any off-diagonal unit other than these $2$. It follows that
$$[D_0(e_{ii}-e_{jj}),z]=0$$
for all such $z$. They generate $\mathfrak{sl}_N$ by taking brackets through a third index, so $D_0(e_{ii}-e_{jj})=0$. This proves the assertion on the diagonal as well.
\end{proof}

We can now perform the reconstruction. In particular no choice of a splitting of the radical has to be retained as part of the data.

{\samepage
\begin{theorem}\label{jet:recover}
For central simple algebras $A,A'$ over a field $F$ of characteristic $0$, an algebra isomorphism $R_2(A)\simeq R_2(A')$ forces the same degree $N$. For $N\ge3$ we have
$$R_2(A)\simeq R_2(A')\quad\Longleftrightarrow\quad A'\simeq A\ \text{ or }\ A'\simeq A^{opp}$$
For $N=2$ all these jet algebras are isomorphic. For $N=1$ the jet algebra is $F$.
\end{theorem}
\par}

\begin{proof}
The dimension of $M/M^2$ is $N^2-1$. For $N\ge3$ set $E=V^*$ and form the intrinsic quotient
$$p:E\otimes E\to L=(E\otimes E)/\mu^*(W^*)$$
By Theorem~\ref{jet:symbol} the actual bracket induces an isomorphism $b:L\to E$. Write $p(x,y)=p(x\otimes y)$. Solve for a linear map $c:L\to E$ the equations
$$p(c p(x,y),z)+p(c p(y,z),x)+p(c p(z,x),y)=0$$
using any basis of $E$. The map $b$ solves them. Applying $b$ to these equations shows that $D=cb^{-1}$ satisfies Lemma~\ref{jet:jacobi}. Thus the solution space is precisely the line $Fb$.

Any nonzero solution gives a Lie bracket on $E$ isomorphic to the original one, since multiplication by $a$ carries the bracket $a[\,\cdot\,,\,\cdot\,]$ to the original bracket for $a\ne0$. Lemma~\ref{lie:sign} now determines the algebra up to opposite.

Conversely, an isomorphism of algebras induces an isomorphism of jets by universality. On reversing both products the same linear coaction gives
$$F(G^+(A^{opp}))\simeq F(G^+(A))^{opp}$$
as Hopf algebras. Indeed the coaction is multiplicative for the reversed products, and the construction is inverse to itself. The antipode is an augmented algebra isomorphism from $B$ to $B^{opp}$ since $S^2=id$ by the symmetric trace pairing. This proves the converse, even with $R_2$ replaced by $R_r$ for any $r$.

For $N=2$ the bracket $\bigwedge^2\mathfrak g\to\mathfrak g$ is onto between spaces of dimension $3$. Thus $\ker\beta$ is the symmetric square and the only quadratic relations are commutators. The radical description gives
$$R_2(A)\simeq F[x,y,z]/(x,y,z)^3$$
for every quaternion algebra. The scalar case follows directly.
\end{proof}

For the quaternions the Lie bracket of first derivatives uses the coproduct. This is precisely the extra information which distinguished the $2$ rational algebras in our example. For larger degrees the opposite ambiguity can be genuine even over $\mathbb Q$.

{\samepage
\begin{example}
Let $L=\mathbb Q(\xi)$ where $\xi^3+\xi^2-2\xi-1=0$. For a generator $\sigma$ of the cyclic Galois group form the algebra
$$A=L\oplus Lu\oplus Lu^2,\qquad u^3=2,\qquad ux=\sigma(x)u\quad(x\in L)$$
Then $A$ and $A^{opp}$ are nonisomorphic of degree $3$, with isomorphic jet algebras in every order.
\end{example}
\par}

\begin{proof}
The polynomial is irreducible modulo $2$ and has discriminant $49$. Hence the extension is cyclic of degree $3$ and $2$ is inert. Every norm from $L^\times$ has $2$-adic valuation divisible by $3$, so $2$ is not a norm. By the cyclic algebra criterion of Gille and Szamuely \cite{GS}, the Brauer class is nonzero and has order $3$, since $2^3$ is a norm. Its inverse is therefore different. Apply Theorem~\ref{jet:recover} and its proof.
\end{proof}

For this same division algebra we can write down the small model of Theorem~\ref{inner:small} over $\mathbb Q$. In the triangular matrix take
$$X=\xi,\qquad Y=\xi^2,\qquad Z=u+u^2$$
Indeed, in an eigenbasis of $\xi$ after splitting, the matrix of $u$ cycles the $3$ eigenlines with nonzero weights. Thus every off-diagonal entry of $Z$ is nonzero. The $6$ ordered differences of the roots of the cubic are distinct. Otherwise the roots would form an arithmetic progression, with middle term $-1/3$, impossible by irreducibility. The Vandermonde argument of Lemma~\ref{inner:generic} applies with each column multiplied by the corresponding nonzero entry of $Z$. In particular the $65$-dimensional algebra of jets has a $4$-dimensional quotient which tests every intertwiner.

There is a way to distinguish the products while keeping the order fixed at $2$. We simply remember how the coefficients act on the original vector space. No multiplication on that space is given.

{\samepage
\begin{theorem}\label{jet:action}
For $A$ central simple over $F$ of characteristic $0$, the algebra $R_2(A)$ together with a vector space $V$ and the linear map
$$\rho:V\to V\otimes R_2(A),\qquad \rho=(id\otimes q_2)\alpha$$
on the underlying space $V$ of $A$ determines $A$ up to algebra isomorphism. The same holds if we retain only the restriction to $W_A$.
\end{theorem}
\par}

\begin{proof}
The scalar algebra is immediate. All intertwiner equations used here are linear over $F$, so their solution spaces commute with scalar extension. From $\rho$ on $V$ the invariant vectors and invariant forms are computed by solving $\rho(v)=v\otimes1$ and $(f\otimes id)\rho=f(\,\cdot\,)1$. By Theorem~\ref{inner:two} these are the unit line and the trace line. The kernel of any nonzero invariant form gives $W_A$.

Starting with this space, multiply coefficients in the given order to define $\rho_2$ on $W_A\otimes W_A$. Solve the linear equation
$$\rho C=(C\otimes id)\rho_2$$
for $C:W_A\otimes W_A\to W_A$. By Theorem~\ref{inner:two} and the fusion rule for $W_1\otimes W_1$ the solution space is the line of the projected multiplication $C_A$. Here the theorem applies to the direct summand $W_A$ by extending maps by zero on the scalar summands.

Choose a nonzero solution $C$. Lemma~\ref{colin:product} gives the scalar form $b$ from its associator. Replacing $C$ by $sC$ replaces $b$ by $s^2b$, which is absorbed by the change $x\mapsto sx$ on $W_A$. Thus we recover the algebra over $F$ by adjoining the unit and setting $xy=b(x,y)1+C(x,y)$.
\end{proof}

At order $1$ the coefficient algebra is commutative. Reversing both products then leaves the same linear map on the same vector space, since $R_1^{opp}=R_1$. Thus the cubic example also shows why the second derivative is needed in this last reconstruction.

\section{Word reversal and the Lie bracket}

On $F(O_N^+)$ reversing each word and fixing each coefficient $u_{ij}$ defines a linear algebra anti-automorphism. Indeed the orthogonality relations are preserved under this operation. It is also a coalgebra automorphism, as can be checked on the generators. Changes of orthogonal coordinates commute with this operation.

Let $r$ be the restriction to $E_N$ of word reversal on $F(O_N^+)$. Over our ground field this is a linear map. By a form of $(E_N,r)$ we mean a Hopf algebra with a linear reversal which becomes isomorphic to this particular pair over an algebraic closure.

{\samepage
\begin{theorem}
Over a field $F$ of characteristic $0$ the following table classifies the forms up to isomorphism
$$
\begin{array}{|c|c|}\hline
\text{Object over }F&\text{Classifying data}\\ \hline
\text{Form of }F(O_N^+) &(A,\sigma)\\
\text{Form of }(E_N,r)&(A,\sigma)\\
\text{Form of }E_N&A\\ \hline
\end{array}
$$
where $A$ is central simple of degree $N$ and $\sigma$ is an orthogonal involution. Restriction to the projective algebra with reversal gives the identity on pairs. Forgetting the reversal gives $(A,\sigma)\to A$.
\end{theorem}
\par}

\begin{proof}
Over the algebraic closure, reversing a quadratic word on either side of the change of generators interchanges $T$ and $S$. We obtain
$$r\theta_P r=\theta_{P^{-t}}$$
Thus the automorphisms commuting with $r$ are exactly the projective classes of matrices satisfying $P^tP\in \bar F^{\times}I$, that is, the group $PGO_N$ over the algebraic closure. These are precisely the changes of generators of $F(O_N^+)$ by the orthogonal classification in \cite{GL,OB}. Lemma~\ref{p:alpha} identifies the restriction map with the identity on $PGO_N$.

For clarity, a descent cocycle for $F(O_N^+)$ acts on $u$ by $u\to P^{-1}uP$ in addition to the action on the coefficients. It preserves the even subalgebra, whether or not $u$ itself descends as a matrix of size $N$. The restricted cocycle acts by $\theta_P$. Conversely every descent cocycle preserving $r$ lifts uniquely through this restriction isomorphism. The same holds for changes of descent data.

Finally the usual classification by $H^1(F,PGO_N)$ gives the pairs $(A,\sigma)$, while $H^1(F,PGL_N)$ classifies central simple algebras of degree $N$, see \cite{GS,kmr}. These are ordinary Galois descent sets. The algebras in question are finitely generated, so the images of their generators under a splitting isomorphism and its inverse involve only a finite extension. The inclusion of the $2$ groups is the inclusion of the automorphisms of the matrix algebra preserving transpose into all its automorphisms. This proves the last assertion.
\end{proof}

The type of the reversal matters. Indeed over the algebraic closure any linear anti-algebra coalgebra involution on $E_N$ has the form $\theta_P r$, since its product with $r$ is a Hopf automorphism. Its square is the identity precisely when $P^t=\pm P$. Conjugation by $\theta_Q$ replaces $P$ by $QPQ^t$. Thus for even $N$ there is also a skew-symmetric possibility, which does not define a form of the pair considered above.

The fundamental tensor of the full Hopf form has a convenient description over the ground field. For a central simple algebra $A$ with orthogonal involution $\sigma$, put $B(A,\sigma)$ equal to the quotient of the tensor algebra of $A^*$ defined by the coefficients in the first factor of
$$U^\sigma U=UU^\sigma=1,\qquad U^\sigma=(\sigma\otimes{id})U$$
where $U\in A\otimes B(A,\sigma)$ is the image of the canonical degree-one tensor. Its coproduct is $({id}\otimes\Delta)U=U_{12}U_{13}$ and its counit gives $1_A$. After splitting the pair these are exactly the defining relations and structure maps of $F(O_N^+)$. This gives the descent of the orthogonal Hopf algebra in \cite{GL}.

{\samepage
\begin{theorem}
Let $A$ be central simple of degree $n\ge2$ in characteristic $0$ and $\sigma$ an orthogonal involution. Put $G=G^+(A)$ and let $E=F(G)$ be the projective form with the associated reversal $r$. The Lie algebra $\mathfrak d(E)$ together with $f\mapsto f\circ r$ determines $(A,\sigma)$ up to isomorphism. The Lie algebra of first derivatives of $B(A,\sigma)$ is the fixed Lie subalgebra for this action.
\end{theorem}
\par}

\begin{proof}
By Proposition~\ref{der:ident} we have $\mathfrak d(E)=\mathfrak g=\mathfrak{sl}_1(A)$. To identify the action on derivations we may split the pair, so that $\sigma$ becomes transpose. Write $\alpha$ for the coaction on $A$. Reversing the quadratic word in $\alpha(e_{jl})_{ik}=u_{ij}u_{kl}$ gives
$$({id}\otimes r)\alpha=(\sigma\otimes {id})\alpha\sigma, \qquad \theta(X)=-\sigma(X)\quad(X\in\mathfrak g)$$
where $\theta$ is the induced map on inner derivations. In fact $\sigma\,[X,\sigma(x)]=[-\sigma(X),x]$. These identities descend to $F$. For the full form, substitution of $1+tX$ for $U$ over the dual numbers with $t^2=0$ gives precisely $X+\sigma(X)=0$. Such $X$ has reduced trace $0$ since $\sigma$ preserves reduced trace. The coproduct $U_{12}U_{13}$ gives the usual commutator. Restriction to the projective algebra acts by the corresponding inner derivation, by differentiating $U(x\otimes1)U^{-1}$. This proves the fixed algebra assertion.

For recovery, let $T$ be a Lie isomorphism intertwining the $2$ maps $\theta$. It preserves $b$ by the Killing form calculation. In degree $2$ the quaternion formula already gives the product. In degree at least $3$ use Lemma~\ref{lie:sign}. If the sign is negative, compose $T$ with the target $\theta$. This preserves the intertwining condition and flips the sign since
$$J(\theta X,\theta Y)=-\theta J(X,Y)$$
for the symmetric traceless product $J$ of that lemma. The unit extension now preserves multiplication and intertwines the $2$ involutions.
\end{proof}

The sign in Lemma~\ref{lie:sign} distinguishes the product from its opposite. Here the orthogonal involution supplies the extra operation on the Lie algebra which lets us correct that sign.

The same correction works for either type of involution fixing the center. In fact the center need not be split.

{\samepage
\begin{corollary}\label{jets:marked}
Let $A$ be a finite dimensional semisimple algebra over a field $F$ of characteristic $0$, with an involution $\sigma$ fixing its center pointwise. Put $G=G^+(A)$. On $B=F(G)$ define $r_\sigma$ by
$$({id}\otimes r_\sigma)\alpha=(\sigma\otimes{id})\alpha\sigma$$
The Lie algebra $\mathfrak d(B)$ with the action of $r_\sigma$ determines the product of the noncommutative simple factors of $(A,\sigma)$ over $F$, including their centers. This holds for either type on each factor. For an arbitrary finite dimensional semisimple algebra $A$ in characteristic $0$, without a chosen involution, the unmarked Lie algebra determines the noncommutative simple factors of $A$ up to taking opposites, after identifying their centers.
\end{corollary}
\par}

\begin{proof}
The right side is a trace preserving coaction with values in $A\otimes B^{opp}$, since both products are reversed. Universality gives a coalgebra map reversing multiplication, and applying it twice fixes the generating coefficients. On inner derivations its action is $X\mapsto-\sigma(X)$ by the same calculation as above. The commutative factors have zero derivation algebra.

Write $A_j$ for the noncommutative simple factors and $L_j$ for their centers. The Lie algebra is the direct sum of the $\mathfrak{sl}_1(A_j)$ viewed over $F$, by Proposition~\ref{der:ident}. Its centroid, the endomorphisms commuting with all adjoint actions, is $\prod_j L_j$. Indeed this algebra acts faithfully, and extension to an algebraic closure commutes with the linear equations for the centroid. There the Lie algebra is a sum of simple traceless matrix Lie algebras, one per embedding of each $L_j$. A commuting map preserves every summand since it is spanned by its own brackets, and acts there by a scalar by Schur's lemma. This proves the equality by dimensions. The zero Lie algebra requires no factors.

An isomorphism transports the primitive idempotents of this centroid and identifies the corresponding fields. The resulting maps on the summands are linear over the identified fields. Apply the sign argument over each such field. It used only the identity $J(\theta X,\theta Y)=-\theta J(X,Y)$ for $\theta=-\sigma$, valid for both types. Without a marking, changing the sign of the Lie isomorphism in the negative case gives an associative anti-isomorphism on adjoining the unit. Conversely a negative anti-isomorphism on the traceless subspace preserves brackets. This proves both assertions.
\end{proof}

The order bound of Section~\ref{julien:order} and the first-order statement here concern different data. To recover an arbitrary coefficient in degree $d$ one needs distributions of order $2d$ on a matrix block. To distinguish orthogonal pairs up to isomorphism it suffices to know the Lie bracket in order $1$ and the reversal on that Lie algebra.

\section{Computational checks}

\begingroup
\setlength{\parskip}{3pt}

The programs and reference outputs are available on the authors' GitHub pages (\href{https://github.com/teobanica}{teobanica} and \href{https://github.com/sapinedamo}{sapinedamo}). From the directory \texttt{code1-3-14}, run \texttt{python3 check.py} with Python 3.10 or later and assertions enabled. The program uses only the standard library and compares each output with its reference file, ignoring whitespace. The file \texttt{checks.txt} records a complete run. The file \texttt{README.md} lists the programs and their reference files.

For Theorem~\ref{julien:sharp}, \texttt{projective.py} computes the dimension of $C_d$ by counting reduced words with alternating restrictions on the row and column indices. For $2\le N\le9$ and $1\le d\le12$ all $96$ counts agree with the sums of squared dimensions from the fusion rules. In degree $2$ the program also enumerates the words directly for $N=2,3,4$.

For Theorem~\ref{jets:exact}, \texttt{jets.py} computes the successive dimensions from the cubic denominator of the series. Summing them through order $l$ and counting the words of parity $l$ and length at most $l$ give the same answer in all $200$ cases with $2\le N\le9$ and $0\le l\le24$. For instance, at $N=4$ the first $5$ terms give
$$1+15+210+2926+40755=43907$$
which agrees with the degree-$2$ count of the first program.

For Proposition~\ref{jets:mixed}, the same program enumerates alternating lists of blocks, comparing the $2$ counts in degrees $0$ through $5$. In degree $1$ the missing terms of order $2$ have the following dimensions.
$$
\begin{array}{|c|rrrr|}\hline
\text{Block sizes}&(2,2)&(2,3)&(2,2,2)&(2,3,4)\\
\hline
\text{Missing dimension}&18&48&54&378\\ \hline
\end{array}
$$
For example, the $2$ ordered products for $(2,3)$ contribute $3\cdot8+8\cdot3=48$.

For Theorem~\ref{jets:inverse}, \texttt{recover.py} enumerates all multisets of up to $6$ blocks of sizes $2$ through $7$. It recovers the elementary symmetric functions by formal inversion and compares the resulting polynomial with direct multiplication.

For Corollary~\ref{jets:stop}, \texttt{hankel.py} forms the codimensions by appending letters of distinct neighboring colors. For all $924$ multisets of up to $6$ blocks of sizes $2$ through $7$, including the empty list, it checks the power sums and the first zero Hankel determinant by exact elimination.

For Theorems~\ref{inner:two} and \ref{jet:symbol}, the program \texttt{order2.py} uses integer elimination to compute ranks over $\mathbb Q$. In the first calculation, $X_i$ run through a basis of traceless matrices. For unknowns $P$ and $c_{ij}$ it imposes $Tr(P(x))=0$ and
$$P(xy)-P(x)y-xP(y)=\sum_{i,j}c_{ij}[X_i,x][X_j,y]$$
on matrix units. The table gives the ranks with the columns of $P$ alone, with all columns, and with the equations $\sum c_{ij}[X_i,X_j]=0$ added.
$$
\begin{array}{|c|rrr|r|}\hline
N&P&(P,c)&\text{With bracket}&\dim\{c\}\\ \hline
2&13&16&16&6\\
3&73&81&81&56\\
4&241&256&256&210\\ \hline
\end{array}
$$
The last column is the dimension of the projection of the solution space onto the $c$ coordinates. It equals $(N^2-1)^2$ minus the increase in rank from the first to the second calculation.

For the tensor calculation we identify $M_N^{\otimes k}$ with the endomorphisms of $(\mathbb Q^N)^{\otimes k}$. The first derivatives act by commutators with the infinitesimal action of $GL_N$. Commuting with these operators is equivalent to commuting with the group, by exponentiating elementary nilpotents and using the diagonal weights. Schur-Weyl duality gives a spanning family of first-order invariants indexed by permutations $\pi$ of $k$ letters. The row at the matrix units $e_{i_1j_1},\ldots,e_{i_kj_k}$ has entries
$$\prod_{s=1}^k\delta_{j_s i_{\pi(s)}}$$
as $\pi$ varies. Its support is empty unless the $2$ index lists have the same multiplicities.

The program takes the rank of this array, then subtracts the rank of the rows for which some assignment of $1+E_{12},1+E_{23}$ to $2$ labels and $1$ to the others gives
$$\prod_{s=1}^k g_{i_s}g_{j_s}^{-1}\ne1$$
in the indicated order. Such entries must vanish for a second-order invariant. The surviving dimension is an upper bound, attained in every case by the noncrossing pairings.
$$
\begin{array}{|c|rrrrr|}\hline
N\backslash k&1&2&3&4&5\\ \hline
2&1&2&5&14&42\\
3&1&2&6&23&103\\
4&1&2&6&24&119\\
5&1&2&6&24&120\\ \hline
\text{Order }2&1&2&5&14&42\\ \hline
\end{array}
$$
The first $4$ rows give the first-order dimensions. The last row is common to the $4$ sizes. For example, for $N=3$ and $k=5$ the full array has rank $103$ and the discarded rows have rank $61$. These are ranks of systems of linear equations, so repeated rows can be dropped.

For Theorem~\ref{inner:small} the program \texttt{triangle.py} takes $X$ diagonal with entries $2^i$, $Y=X^2$ and $Z$ the matrix of ones. For $3\le N\le6$ it verifies both inverse identities, the traces of $86$ matrix units and all $2258$ ordered products of units within each size. The commutator of the weights at $e_{12}$ and $e_{23}$ is $48E_{13}$. The ranks of the lists $W_r$ are $6,12,20,30$ and become $8,15,24,35$ on adding the brackets $[W_1,W_r]$.

These finite checks concern split algebras. The passage to nonsplit algebras uses scalar extension and the existence argument over $F$ in Lemma~\ref{inner:generic}.

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}